\documentclass[11pt,twoside]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=1\fi
\usepackage[letterpaper,textwidth=6.32in,textheight=8.86in,top=1.08in,headheight=20pt,headsep=15pt,footskip=27pt,centering]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage{xcolor}
\usepackage[numbers,sort&compress]{natbib}
\definecolor{ink}{HTML}{13384F}
\definecolor{teal}{HTML}{006858}
\definecolor{ruleblue}{HTML}{94B2B5}
\usepackage[colorlinks=true,linkcolor=ink,urlcolor=teal,citecolor=teal,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Prediction and Two-Means in Unlabeled Gaussian Mixtures},pdfauthor={Joshua Nunley}}
\makeatletter
\newcommand{\roundhead}[1]{\vbox{\hbox to\textwidth{\sffamily\small\color{ink}#1}\vskip5pt{\color{ruleblue}\hrule height .45pt}}}
\def\ps@running{\let\@oddfoot\@empty\let\@evenfoot\@empty
\def\@oddhead{\roundhead{Prediction and Two-Means in Unlabeled Gaussian Mixtures\hfil\color{teal}\bfseries\thepage}}
\def\@evenhead{\roundhead{\color{teal}\bfseries\thepage\hfil\color{ink}\mdseries Joshua Nunley}}}
\renewcommand\section{\@startsection{section}{1}{\z@}{-2.3ex plus -.7ex minus -.2ex}{1.1ex}{\large\bfseries\color{ink}}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}{-1.95ex plus -.6ex minus -.2ex}{.75ex}{\normalsize\bfseries\color{ink}}}
\makeatother
\newtheoremstyle{result}{7pt plus 1pt}{6pt plus 1pt}{\itshape}{}{\bfseries\color{ink}}{.}{.45em}{}
\theoremstyle{result}
\newtheorem{theorem}{Theorem}

\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\BlackBox}{\ensuremath{\blacksquare}}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\N}{\mathcal N}
\newcommand{\KL}{D_{\mathrm{KL}}}

\newcommand{\Law}{\mathcal L}

\newcommand{\tr}{\operatorname{tr}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\cov}{\operatorname{Cov}}
\newcommand{\dd}{\mathrm{d}}

\newcommand{\lead}[1]{\par\smallskip\noindent{\bfseries\color{ink}#1}\enspace}
\newcommand{\fin}{\hfill\BlackBox\par}
\allowdisplaybreaks[1]
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\diag}{\operatorname{diag}}

\newcommand{\eps}{\varepsilon}

\newcommand{\mat}{\mathbf X}

\newcommand{\cF}{\mathcal G}

\newcommand{\mathscr}{\mathcal}

\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink} Prediction and Two-Means in\\[4pt]Unlabeled Gaussian Mixtures\par}
\vspace{10pt}
{\large Joshua Nunley\par}
\end{center}
\vspace{3pt}
\begingroup\small\noindent
{\sffamily\bfseries\color{teal}Abstract}\enspace
We study two equally likely spherical Gaussian populations with opposite unknown means when dimension and sample size grow proportionally. We characterize the joint distributions of fitted projections and hidden labels, both with full data and with a sublinear fraction of all scalar linear measurements. Above the detection threshold a single estimated direction supplies a mark for a residual Gaussian fitting problem. A second calculation identifies the empirical two-means optimum, including the training and fresh label correlations of every near optimum. At distance $\delta$ above threshold both correlations have order $\delta^{3/4}$, while signs of the leading principal component give order $\delta^{1/2}$. For sufficiently strong signals the comparison reverses. An algorithm reaches the training optimum to fixed accuracy in logarithmically many matrix products. Stopping it early gives strictly better label prediction throughout the detectable regime.
\par\endgroup
\medskip
\section{Choosing a direction from the observations}

Fitting two clusters and predicting which population generated a point give different answers even in a symmetric model. Consider the rows $X_i^\top$ of an $n$ by $d$ data matrix $\mat$, with
\[
 X_i=\sqrt\theta\,\eta_i v_*+Z_i,\qquad
 \eta_i\ \text{iid fair signs},\qquad Z_i\ \text{iid }\N(0,I_d).
\]
The two arrays are independent. Only the matrix is observed. The axis $v_*$ is a unit vector, $\theta\ge0$ is fixed and $n,d\to\infty$ with $\sqrt{d/n}\to u\in(0,\infty)$. A procedure may use the parameters and an independent random seed. For bounds on arbitrary procedures take $v_*$ uniform independently of the arrays. Joint right rotation equivariance in law of the output and all reference directions gives the corresponding bounds at each fixed axis. Statements about the empirical optimization problem itself hold for every fixed axis.

\lead{The two questions.}
Suppose first that we fit two centers by minimizing the average squared distance to the nearer center. A successful fit in this sense might seem especially informative about population membership. In fact, with $\delta=\theta-u\downarrow0$ after the dimension limit, its advantage over guessing is of order $\delta^{3/4}$, while taking signs of the leading principal component gives order $\delta^{1/2}$. Their ranking reverses at sufficiently large fixed signal strength. More surprisingly, at \emph{every} $\theta>u$ the algorithm below for optimizing the fit passes through a better classifier along the way.

Now allow any procedure choosing a fixed number of orthonormal directions. What joint distributions can the resulting scores have with the hidden signs? Above threshold, one can first predict a single direction, keep its scores and then solve a Gaussian projection problem with observable row information. The extent of the remaining freedom depends on whether the procedure sees the whole matrix or just a sublinear fraction of its entries' worth of adaptive linear measurements. The prediction step is common to the two experiments.

\lead{Conventions.}
Training gain is the decrease in mean squared distance from using the origin alone. Excess test loss is conditional expected loss on an independent row at the same axis, less the optimal population loss. Condition here on all training information and the true axis. Correlation means average product of signs on the sample, or conditional expected product on a fresh row. Interchanging the two names is allowed once, consistently across training and testing. A near optimum has vanishing additive error in probability. All directional statements about a fit use its line of centers. Ties can be decided measurably. We write $\Law_n$ for empirical law and $W_2$ for the least root mean square distance in a coupling. Unless indicated, limits of random summaries are in probability. Product counts refer to applications of $\mat$ or $\mat^\top$ to one vector, with real arithmetic and constants allowed to depend on fixed accuracy and model parameters.

\lead{Relation to earlier work.}
Rank-one inference gives a limiting overlap and motivates a prediction iteration \citep{lesieurcluster,layered,lelmix}. A bound on overlap alone says little about an empirical distribution chosen after seeing the data. We draw on projection pursuit \citep{mz,hss}, in particular the unrestricted marked Gaussian law theorem \citep{full} and the finite prediction experiments for adaptive access \citep{restricted}. In those problems the Gaussian residual is available independently of the marks. Here its axis must itself be estimated on the sample. We obtain a replacement in joint law and a separate argument for discontinuous measurements. For two-means, the pure noise calculation of \citet{rounds} supplies the centered curvature comparison. Opposite means require a field inequality, a proof of balance allowing the bisector to move and a way to attain the constrained optimum without observing the signs.

Section~\ref{sec:regions} gives the two regions. Sections~\ref{sec:hopfield}--\ref{sec:mixtureamp} prove the training and classification results. Section~\ref{sec:mixbayes} explains early stopping and establishes the prediction facts. Sections~\ref{sec:replacement}--\ref{sec:hiddenregion} prove the region statements. Appendix~\ref{sec:hopfieldexternal} treats the field inequality.
\section{The region of fitted laws}\label{sec:regions}

\lead{The prediction coordinate.}
With $G$ standard normal independent of $\eta$, let
\[
    \mathcal D(z)=\E\tanh^2(z+\sqrt z\,G),\qquad z\ge0 .
\]
For $\theta>u$ write $p$ for the unique positive solution of
\begin{equation}\label{eq:bayfixed}
             \frac{p}{1-p}=\frac{\theta}{u^2}\mathcal D(\theta p).
\end{equation}
For $\theta\le u$ put $p=0$. To check uniqueness, in the channel $\sqrt z\,\eta+G$ the posterior mean of $\eta$ is $\tanh(z\eta+\sqrt z\,G)$. Conditioning and Gaussian integration by parts give
\[
 \mathcal D(z)=\E\tanh(z+\sqrt z\,G),\qquad
 \mathcal D'(z)=\E\operatorname{sech}^4(z+\sqrt z\,G).
\]
For the derivative differentiate the first expectation, then replace an odd factor $\tanh$ against any even weight by $\tanh^2$ using the same conditioning. The absolute value $|z+\sqrt z\,G|$ is strictly stochastically increasing by differentiating its interval probabilities. Hence $\mathcal D$ is strictly concave, with $\mathcal D(0)=0$, $\mathcal D'(0)=1$, proving the assertion.

For $\theta>u$ define
\begin{equation}\label{eq:ampbay}
 \begin{aligned}
     m&=\sqrt{\theta p},\qquad f(y)=\tanh(my),\qquad
     Y=m\eta+G,\\
     a&=\E f(Y)^2=\mathcal D(m^2),\quad
     D=\sqrt{\theta a^2+u^2 a},\qquad \beta=u^2/D .
 \end{aligned}
\end{equation}
Set $\zeta=Y+\beta f(Y)$, $\nu=\Law(\zeta)$ and define $H$ by $H(y+\beta f(y))=f(y)$. The change of variable is increasing onto the line. Thus $\E[\eta\mid\zeta]=H(\zeta)$ and $\E H(\zeta)^2=a$.

\lead{Two Gaussian inputs.}
Retain an initial Euclidean mark $J$ independent of all Gaussian increments, and an independent atomless seed. Write $M(V)=\E VV^\top$, with $A:B=\tr(A^\top B)$. In both experiments the output is a joint law of $(J,U)$ with prescribed mark marginal and finite second moment.

For full access use every continuous piecewise linear increasing matrix path $S$ from $0$ to $I_r$ on $[0,1]$, in positive semidefinite order. Let $B$ start at zero with independent centered Gaussian increments of covariance $\dd S_t$. The filtration $\cF_t$ includes $J$, seed and past increments. For every positive definite price path given by
\begin{equation}\label{eq:priceflow}
 K_t^{-1}=C+\int_t^1\lambda(s)\,\dd S_s,\qquad C\succ0,
\end{equation}
where $\lambda$ is a nonnegative nondecreasing scalar step function, require
\[
 \inf_D\left\{K_0:M(D)+\int_0^1 M(D-\E[D\mid\cF_t]):\dd K_t\right\}
                 \le\int_0^1 K_t:\dd S_t .
\]
Take a separate infimum for each test over square integrable terminal $D$ with $(J,B_1+uD)$ having the proposed law. These are the tests of \citet[Theorem~7]{full}. For independent Gaussian rows and iid observed marks they describe all weak limits over frames simultaneously almost surely. The trimming lemma in the same work gives approximation in $W_2$ with the marks kept fixed for the marks used here.

For restricted access use the $W_2$ closure of the following finite experiments from \citet{restricted}, retaining the mark. For $0=S_0\preceq\cdots\preceq S_k=I_r$, take independent $g_j\sim\N(0,S_j-S_{j-1})$. Let $\cF_j$ be generated by the first $j$ increments, mark and seed. Set
\begin{equation}\label{eq:remaining}
 U=\sum_{j=1}^k g_j+uD,\quad M(D)\preceq I,\quad
 M(D-\E[D\mid\cF_{j-1}])\preceq I-S_j\qquad(1\le j\le k)
\end{equation}
with $D$ measurable at $k$. The error before each observation must fit in the budget remaining after it. We give details of the marked extension in Section~\ref{sec:hidread}.

\lead{The sign convention.}
Above threshold let $e$ be the data-based unit predictor of~\eqref{eq:baystat} with slowly improving accuracy. Fix its sign by positive inner product with one common, independently randomized fixed-accuracy run of the same procedure on the same data. Choose accuracy as in Section~\ref{sec:hidread}. Use the same run for selection and evaluation, charging its cost when used. For evaluation only, orient the latent pair $(v_*,\eta)$ together to have $v_*^\top e\ge0$. Below and at threshold omit $e$ and use the original pair.

For $\theta>u$ and fixed frame size $r$, the following experiment defines a compact set of summaries, using the weak topology on probability measures. Take a vector $l\in\R^r$ of norm at most one. Take any law of $(\zeta,U)$ passing the full-access tests with $J=\zeta\sim\nu$. Here $U\in\R^r$ denotes the whole projected row of the residual experiment, including its Gaussian part. Set
\begin{equation}\label{eq:hidreg}
      T=l\zeta+(I-ll^\top)^{1/2}
               \left(U-\frac{\E[U H(\zeta)]}{a}\,H(\zeta)\right).
\end{equation}
Draw a sign $\eta'$ conditionally on $\zeta$ with mean $H(\zeta)$ and independent of $U$ given $\zeta$. The output is
\[
            \left(l,\sqrt p\,l,\Law(\zeta,T,\eta')\right).
\]
For $\theta\le u$ drop $l,\zeta$ from the output, take population overlap zero, $T=U$ in the ordinary unmarked unrestricted region and an independent fair sign.

\begin{theorem}[Region of observable fits and their true labels]\label{th:hidreg}
Under the prior or equivariance convention of Section~1, for each data-based orthonormal frame $Q$ with $r$ columns, $Q^\top Q=I_r$,
\[
    \left(Q^\top e,\ Q^\top v_*,\
           \Law_n(\mat e,\mat Q,\eta)\right)
\]
has distance tending to zero in probability from the stated set, with the indicated omissions below and at threshold. Conversely any prescribed member can be approached in probability, even with $W_2$ in the law component, using only the observations and independent randomization. The attaining procedure works at every fixed $v_*$.
\end{theorem}

The bound with hidden labels holds for each procedure. Maximizing over all frames using the labels before applying the bound would give a different problem.

In the second experiment use the restricted input instead. A scalar measurement is $\tr(A^\top\mat)$ with $A$ chosen measurably from previous answers and the seed. Answers are exact. The count has a deterministic bound. In particular the high-accuracy $e$ in the evaluation is not free side information for the procedure.

\begin{theorem}[Adaptive measurements with a hidden direction]\label{th:hidread}
For $o(nd)$ arbitrary adaptive scalar linear measurements of the mixture data, the conclusions of Theorem~\ref{th:hidreg} hold with this second set in place of the original set. The output frame is selected before its law is evaluated. Selection and evaluation use the same realization of the reference predictor described in Section~\ref{sec:hidread} to fix the sign. At every fixed weak tolerance the upper bound holds for a sufficiently small positive fraction of all entries' worth of linear measurements, with violation probability tending to zero. Attainment to fixed tolerance uses $O(\log d)$ matrix-vector products for $\theta>u$, and $O(1)$ below and at threshold, with $O(nd)$ arithmetic per product. Processing of the linear observations is unrestricted.
\end{theorem}
\section{The price for a fixed population overlap}\label{sec:hopfield}

Fix $\alpha=(v_*^\top q)^2<1$ and orient $q$ towards $v_*$. In coordinates starting at $v_*$, the first column is $G+\sqrt\theta\,\eta$ rowwise, independent of the remaining Gaussian matrix. Divide scores by $\sqrt{1-\alpha}$. The mark and starting displacement are
\[
 J=(G,\eta),\quad x=\alpha/(1-\alpha),\quad h=\sqrt{\theta x},\quad
 W=\sqrt x\,G+h\eta .
\]
Put $a_0=\sqrt{2/\pi}$. Here $G$ is standard normal independent of the fair sign. We can keep both variables for the purpose of bounding a maximum, even though the algorithm will have access to neither.

Write $B$ for standard Brownian motion and $\cF_t$ for its past enlarged at zero by an independent atomless seed and, when present, an independent vector mark $J$ of finite second moment. Denote conditional expectation by $P_t$. For a positive continuous nondecreasing price $k$ and $U\in L^2(\cF_1)$ let
\[
 C_k(U)=k(0)\E U^2+\int_0^1 \E(U-P_tU)^2\,\dd k(t)
       =\int_{[0,1]}k\,\dd\Gamma_U,\qquad
 \Gamma_U(t)=\E(P_tU)^2,\quad\Gamma_U(0-)=0 .
\]
The second equality follows by integration by parts. The squared initial projection is charged at $k(0)$. The martingale has a continuous version after time zero.

\lead{Unrestricted directions.}
Use the necessity direction of \citet[Theorem~7, feasibility at a fixed mark law]{full}, with one column and schedule $t$. For iid marks observed alongside independent rows, almost surely every subsequential weak limit of the empirical laws of $(J_i,Z_i^\top q)$ for independent Gaussian rows $Z_i$ in the residual dimension has, for each price specified below and each $\eps>0$, a representation
\begin{equation}\label{eq:marked}
   (J,Y),\quad Y=B_1+U,\qquad C_k(U)\le u^2\int_0^1 k(t)\dd t+\eps .
\end{equation}
The theorem uses $U=uD$. The required reciprocal $R=1/k$ is positive, nonincreasing, concave and piecewise linear. We can drop piecewise linearity by interpolation. Indeed $\E U^2\le C_k(U)/k(0)$, and the change of cost under a uniform perturbation of price is at most $\|\Delta k\|_\infty\E U^2$. Each test may use its own coupling. In this section $U$ denotes the displacement alone. In Section~\ref{sec:regions} it denoted the entire projected row. The Gaussian operator norm bound $\|\mat\|_{\op}=O_p(\sqrt n)$ (also eventually almost surely by Gaussian tails) ensures tightness and uniform integrability of first moments. It leaves open escape of second moments.

\lead{The quadratic dual.}
For $c=R(1)>0$ and $\gamma=-R'_+$ let
\[
 T^R=cT+\int_0^1\gamma(t)P_tT\,\dd t .
\]
This weights the orthogonal increments of the martingale $P_tT$ by $R(t)$, including its initial value. Indeed integrate by parts against $R$. Equivalently approximate the integral of the projections by sums and use $P_sP_t=P_{\min(s,t)}$. Polarizing $C_k$ therefore gives
\begin{equation}\label{eq:square}
  2\E UT=C_k(U)+\int_{[0,1]}R\,\dd\Gamma_T-C_k(U-T^R),\qquad
  C_k(U-T^R)\ge k(0)\E(U-T^R)^2 .
\end{equation}
In applying this to a sign coupled with $Y$, we may add independent seed randomness to realize its conditional distribution. This preserves the cost of $U$.

\subsection{The minimizing price and its first contact}

Minimize over continuous nonnegative concave nonincreasing $R$ on $[0,1]$, positive before one. Write $c=R(1)$ and $\gamma$ for the right-continuous version of $-R'$ on $[0,1)$. Thus $\gamma$ is nonnegative, nondecreasing and integrable. For a terminal sign $S$ in the Brownian experiment set
\[
 S_t=\E[S\mid\cF_t],\qquad
 \Gamma_S(t)=\E S_t^2,\qquad \Gamma_S(0-)=0.
\]
So $\dd\Gamma_S$ is a probability measure with possible atom at zero but none at one. Define
\begin{equation}\label{eq:hopmin}
 \mathcal F(R)=\frac{u^2}2\int_0^1\frac{\dd t}{R(t)}
     +\sup_{S=\pm1}\left\{\E S (W+B_1)+\frac12\int_{[0,1]} R\,\dd\Gamma_S\right\}.
\end{equation}
Here $F_\theta(x)=\min_R\mathcal F(R)$ and we admit an infinite reciprocal integral. Since $\int R\,\dd\Gamma_S=c+\int\gamma\Gamma_S$, the sign term has a control representation. At every $R$ with $c>0$, \eqref{eq:marked} and \eqref{eq:square} with $T=\operatorname{sign}(W+Y)$ give $\E|W+Y|\le\mathcal F(R)$ on every unrestricted limiting law. Finite values can be approached after adding a small positive constant by monotone convergence.

There is a unique minimizer $R$. The constant sign and the inverse term bound $R(0)$ above and away from zero on bounded sublevels. Take a convergent subsequence on $[0,1)$ using concavity, monotonicity and $R(t)\ge(1-t)R(0)$. Set the value at one by continuity from the left. Fatou's lemma and passage for each fixed sign prove existence. Strict convexity of the reciprocal term proves uniqueness.

For the sign term use the zero-temperature Parisi equation and associated diffusion
\[
 v_t+\tfrac12(v_{xx}+\gamma v_x^2)=0,\quad v(1,x)=|x|,
\]
\[
 \dd X_t=\dd B_t+\gamma(t)v_x(t,X_t)\dd t,\quad X_0=W,
 \qquad b_t=v_x(t,X_t).
\]
We use the zero-temperature equation for general integrable nondecreasing coefficients as in \citet[Section~3]{chenzero}, in particular the control representation, the local derivative bounds, stability of the spatial derivatives under $L^1$ approximation of the coefficient, and the martingale identity for $b_t$. These facts are for any such coefficient, without an optimality requirement. Here $X$ extends continuously to time one by boundedness of $b$, and $X_1$ has density at most $1/\sqrt{2\pi}$ by a bridge comparison. Conditional on the Brownian bridge up to $t<1$, raising the endpoint by $h>0$ raises the solution there by at least $h$, since the drift is nondecreasing in position. The density at $t$ is therefore bounded by $1/\sqrt{2\pi t}$. Pass to the weak limit. Since $v(t,\cdot)$ converges uniformly to the absolute value, convexity gives $b_1=\operatorname{sign}(X_1)$ by continuous extension almost surely. More explicitly, for a progressive control $|w|\le1$, It\^o's formula gives
\begin{align*}
 \E v(0,W)&=\E|Z_1|-\tfrac12\E\int_0^1\gamma w^2
           +\tfrac12\E\int_0^1\gamma(w-v_x(t,Z_t))^2,\qquad
 Z_t=W+B_t+\int_0^t\gamma w .
\end{align*}
Taking the supremum of the first two terms, write the absolute value as a maximum over terminal signs and optimize the control at fixed sign by $w_t=S_t$. The simultaneous optimizers are $w=b$ and $S=b_1$. This sign attains the supremum in~\eqref{eq:hopmin}. Indeed the completion of the square in the control formula applies up to any earlier time, with the omitted drift and running cost bounded by a constant times $\int_t^1\gamma$ and omitted Brownian increment of mean absolute value $O(\sqrt{1-t})$.

Write $\Gamma(t)=\E b_t^2$ and $M(t)=\Gamma'(t)=\E v_{xx}(t,X_t)^2>0$ before one, by \citet[Lemma~3.8]{chenzero} and strict positivity of the second derivative. In particular $\Gamma(0)=\E v_x(0,W)^2$, $\Gamma(1)=1$. First $\int_0^1 R^{-2}<\infty$ by varying $R$ upwards by a constant. The derivative of the supremum in~\eqref{eq:hopmin} in that direction is $1/2$. For any competing $\widetilde R$ the derivative of that supremum along the segment from $R$ to $\widetilde R$ is
\[
                    \tfrac12\int (\widetilde R-R)\,\dd\Gamma .
\]
To see this, sandwich the difference quotient by the two optimizing signs. Their $\Gamma$ functions converge pointwise before one to the one at $R$ as the segment parameter tends to zero. Indeed the drifts converge in integrated locally uniform norm on compact time prefixes by the derivative bounds, hence the diffusions driven by a common Brownian motion converge there by Gronwall. Local uniform convergence in space suffices by localization using the integrated bound on both drifts. Integrate against the two integrable coefficients and include the terminal constants. The inverse term can be differentiated by domination.

Set
\[
  h(t)=\Gamma(t)-u^2\int_0^t R(s)^{-2}\dd s,\qquad
  H(t)=\int_t^1 h(s)\dd s .
\]
The first variation gives $h(1)\ge0$ with equality if $c>0$, and
\begin{equation}\label{eq:hopcontact}
          H\ge0,\qquad H=0\quad\text{on the support of }\dd\gamma .
\end{equation}
Here $\gamma(0-)=0$. Indeed increasing the coefficient from $t$ onward gives the test $H(t)$ up to the factor $1/2$. For the reverse direction subtract a small fraction of the measure $\dd\gamma$ on any compact interval, retaining its complement. At each point of support before one we have $h(t)=0$ and $h'(t)\le0$. At zero a contact requires $h(0)\le0$ by the right derivative of $H$, so $h(0)=0$. These local functions $h(t),H(t)$ will only be used in this variation.

Return to the minimizer and restore $k=1/R$. There is no interval up to one on which $\gamma$ is constant. Otherwise $R$ is linear there and $c=R(1)>0$ by integrability of $R^{-2}$. Thus $h(1)=0$. But $M(t)\to\infty$ at one in this case, which gives $h'(t)>0$ near one, contradicting $H\ge0$.

To see the divergence let the final constant be $m\ge0$. On the last interval the transition density from any fixed earlier time $s$ of that interval to $t>s$ is the ordinary Gaussian heat kernel times $\exp(m(v(t,y)-v(s,x)))$ at the two endpoints. This follows by the exponential change of measure since $\exp(mv)$ solves the backward heat equation there. Restricting $X_s$ to a bounded interval of positive probability gives a uniform positive lower bound on the density of $X_t$ near zero as $t\uparrow1$. Further, $v_x(t,\sqrt{1-t})$ tends to $\E\operatorname{sign}(1+Z)>0$ for standard normal $Z$, directly by the last heat step. Evenness and Cauchy--Schwarz on $[-\sqrt{1-t},\sqrt{1-t}]$ yield $M(t)\gtrsim(1-t)^{-1/2}$.

For $x>0$ we claim there is a time $b\in(0,1)$ with
\begin{equation}\label{eq:firstcontactfield}
 \begin{gathered}
   \gamma=0\ \text{on }[0,b),\qquad
   \Gamma(b)=b M(b),\qquad
   R^2 M=u^2\ \text{on }[b,1),\\
   \Gamma(t)>t M(b)\quad(0\le t<b).
 \end{gathered}
\end{equation}
At $x=0$ take $b=0$. Indeed $\Gamma(0)>0$ for $x>0$, excluding contact at zero. For $x=0$ the full contact identity follows directly from \citet[Sections~4--5]{rounds}. For $x>0$ we now prove there can be no interior gap in the support.

To exclude a gap $(l,r)$ with both endpoints in the support, put
\[
      D(t)=\int_0^t R^{-2},\qquad
      N(t)=\Gamma(t)-D(t)R(t)^2 M(t).
\]
At both endpoints $N\ge0$, and $\Gamma/D=u^2$. Since $(\Gamma/D)'=-N/(R^2D^2)$, there must be a negative interior minimum of $N$ unless $N$ vanishes throughout. In the latter case $R^2M$ is constant. At an interior minimum in the former case,
\[
        N'=-D(R^2M)'=0,\qquad (R^2 M)''\le0 .
\]
In either case we have an interior point where $(R^2 M)'=0$, $(R^2 M)''\le0$ and $\Gamma\le D R^2 M\le t M$. But the Brownian motion can start at $\pm h$ and run for time $x$ with zero drift before time zero. Thus $\Gamma<(x+t)M$, and $M'>0$ since $R'=-m<0$ on the gap. For $\theta>0$, Lemma~\ref{lem:fieldcross} in the appendix makes $(R^2 M)''>0$ there, a contradiction.

At $\theta=0$ the same implication follows from the centered inequality of \citet[Section~4]{rounds} on prepending that zero-drift interval. Scale time by $1/(1+x)$, space and value by $1/\sqrt{1+x}$ and the coefficient by $\sqrt{1+x}$ to apply the unit-time result. For the last implication in either case, at a stationary point
\[
 (R^2 M)''=R^2\big(M''-3(M')^2/(2M)\big).
\]
Consequently the support is $[b,1)$, so $h(t)=0$ there and $R^2 M=u^2$ by differentiation. On $[0,b)$ the price reciprocal is constant, say $R_0=R(0)$ (also our notation at $b=0$), and $M'=\E v_{xxx}(t,X_t)^2>0$ by the heat equation, full support and the distinct finite limits of $v_x$. This proves~\eqref{eq:firstcontactfield}.

\subsection{The optimal prediction and its law}

Write $S=b_1$. Set
\begin{equation}\label{eq:fieldU}
  U=R_0 b_0+\int_0^1 R\,\dd b_t
               =cS+\int_0^1\gamma(t)b_t\dd t.
\end{equation}
Here $b_t$ denotes the martingale even when $b$ alone denotes the first contact time. Its weighted increments have squared norms integrating $R^2 M$, with initial contribution $R_0^2\Gamma(0)$. Consequently
\[
  \E U^2=u^2,\qquad
  \|\E[U\mid\mathscr F_t]\|_2^2=
  \begin{cases}R_0^2\Gamma(t)\ge u^2t& (0\le t\le b),\\
                  u^2t& (b\le t\le1).
  \end{cases}
\]
These continuous budgets suffice for approximation by~\eqref{eq:remaining} with $D=U/u$. Use a uniform time grid with mesh $\Delta$ and simulate the conditional Brownian bridges with independent seed randomness. The predictor at the left endpoint misses the right endpoint bound by at most $\Delta$. Divide increments and $D$ by $\sqrt{1+\Delta}$ and append a final independent increment of variance $\Delta/(1+\Delta)$. The budgets now hold and the error tends to zero in $W_2$. The marked construction in Section~\ref{sec:hidread} thus proves existence of the corresponding fits given the marks. This use of an oracle is only for the optimum on a sample.

The same isometry gives $\int R\,\dd\Gamma=u^2\int 1/R$. Hence
\[
 Y_*=W+B_1+U=X_1+cS,\qquad \E|Y_*|=\E S(W+B_1)+\int R\,\dd\Gamma=F_\theta(x).
\]
To see why $c>0$, let $j(t)=\E v_{xx}(t,X_t)$. The differentiated equation, or the second martingale identity used in \citet[Lemma~3.8]{chenzero}, gives
\[
 j(t)=j(0)-\int_0^t\gamma M
       =j(0)-u^2\big(1/R(t)-1/R(0)\big).
\]
Positivity implies $c>0$. Thus $M$ is bounded. As $t\uparrow1$, $j(t)\to0$. Outside $[-\epsilon,\epsilon]$ the integral in space of $v_{xx}$ tends to zero by convexity and convergence to the absolute value. Apply the uniform density bound near time one. Inside this interval Cauchy--Schwarz and bounded $M$ give a bound $O(\sqrt\epsilon)$. Consequently $j(t)=u^2(1/c-1/R(t))$ even before contact since $\gamma=0$ there. We have $\E S B_1=\int j$ by the martingale isometry. Every open interval has positive $X_1$ probability by bounded drift on compact prefixes and arbitrarily small remaining integrated drift.

\lead{Uniqueness even without a computational restriction.}
Consider $Y=W+B_1+U$ and any terminal binary $S$ with $C_k(U)\le u^2\int k+\eps$. Writing $S_t=P_tS$, \eqref{eq:square} gives
\[
 F_\theta(x)+\eps/2-\E SY\ \ge\
 \frac{\E\!\left[\left(U-cS-\int_0^1\gamma S_t\dd t\right)^2\right]}{2R(0)}
       + \E v(0,W)-\E S (W+B_1)-\tfrac12\int_0^1\gamma(t)\E S_t^2\dd t .
\]
The numerator denotes the expectation of the squared error. The last three terms together are nonnegative. More precisely, for $Z_t=W+B_t+\int_0^t\gamma S_s\dd s$ they equal
\[
      \E[|Z_1|-S Z_1]
          +\tfrac12\int_0^1\gamma(t)\E(S_t-v_x(t,Z_t))^2\dd t
\]
by the verification formula. Consequently when $\eps\to0$ and $\E SY\to F_\theta(x)$, $Z_1-X_1$ tends to zero in $L^2$ on each respective input space. Use the same mark and Brownian motion, Cauchy--Schwarz and Gronwall on compact prefixes, then bound each remaining drift integral by $\int_t^1\gamma$. Since $X_1$ has no atom at zero, the signs converge in probability to $\operatorname{sign}(X_1)$. The square term therefore gives $W_2$ convergence to the law of $Y_*$. This identifies the joint weak limit with $J$ in every equality case, by~\eqref{eq:marked} with errors tending to zero. The shift by $c$ away from zero preserves symmetry and the upper density bound.

\subsection{Response to the field}

Gaussian integration by parts gives $\E GS=\sqrt{x}\,j(0)$. With
\[
             j_x=\E v_{xx}(0,\sqrt{x}\,G+h\eta),
                       \qquad d_x=\E[\eta v_x(0,\sqrt{x}\,G+h\eta)]
\]
the same endpoint and isometry proof gives
\begin{align}
  j_x&=u^2(1/c-1/R_0),&
  F_\theta(x)&=x j_x+h d_x+u^2/c,\notag\\
  2\partial_x F_\theta(x)&=j_x+\theta d_x/h,&
  2\partial_\theta F_\theta(x)&=x d_x/h .
 \label{eq:binaryresponse}
\end{align}
At zero field use $d_x/h=j_x$ by continuity. For clarity, the first two identities follow for every parameter from the optimal sign. Along convergent parameters the prices converge locally uniformly before one by compactness and uniqueness, since changing the starting point costs at most the expected absolute change. The slopes converge in $L^1$ on compact prefixes. Even before checking convergence of $c$, the functions $v(0,\cdot)$ converge up to additive constants. In fact on the omitted terminal interval starting at $t$ the value differs from $|y|+\frac12\int_t^1\gamma$ by at most $a_0\sqrt{1-t}$ by testing a constant sign and bounding the absolute drift net of its running cost. Hence use the control formula on the prefix. By convexity and smoothness of the limit, the gradients converge locally uniformly. Thus $d_x$ converges. The first two identities now give continuity of $c$ by eliminating $j_x$, and $L^1$ convergence of the slopes on the entire interval follows. Spatial derivative stability gives the two parameter derivatives by sandwiching the minimum between the changes at the two optimizing prices. For $x>0$ the $G$ term differentiates by Gaussian integration by parts. At zero use the continuous one-sided limits, by the mean value theorem. In particular $A=F_\theta(0)=u^2/c$ and $j_*=j(0)=u/R_0=A/(1+u)$ at $x=0$.
\section{The empirical optimum and the labels}\label{sec:twopop}

For $x\ge0$ put $h=\sqrt{\theta x}$. Take a fair sign $\eta$ and a standard normal $G$, independent. Set
\[
  F_\theta(x)=\min_R\left\{\frac{u^2}2\int_0^1\frac{\dd t}{R(t)}
                       +\frac c2+\E v(0,\sqrt x\,G+h\eta)\right\}.
\]
Here $c=R(1)$ and we use the price class and equation of Section~\ref{sec:hopfield}. Write $a(z)=\E|G+\sqrt z|$ and
\[
       B_\theta(\alpha)=\sqrt{1-\alpha}\,
                           F_\theta\left(\frac{\alpha}{1-\alpha}\right)
               \quad(0\le\alpha<1),\qquad B_\theta(1)=a(\theta).
\]

Define the following constants at $x=0$, using Lemma~\ref{lem:curvaturemixture},
\[
 l_*=-v_{yyyy}(0,0)>0,\qquad K_u=\frac{8j_*}{3(1+u)u^{3/2}l_*},
 \qquad D_u=\frac25 A j_* K_u .
\]

\begin{theorem}[Optimal two-means in the balanced mixture]\label{th:twopop}
At squared overlap $\alpha=(q^\top v_*)^2$ the optimal empirical mean absolute projection tends to $B_\theta(\alpha)$ and the optimal ordinary two-means training gain tends to $u^2+B_\theta(\alpha)^2$, uniformly in $\alpha$. The function $B_\theta$ is strictly concave. Let $\alpha_*$ be its unique maximizer and $A_*=B_\theta(\alpha_*)$. Then
\[
         \alpha_*=0\quad(\theta\le u),\qquad
            0<\alpha_*<1\quad(\theta>u).
\]
Taking the signal limit after the dimension limit,
\[
         \alpha_*\sim K_u(\theta-u)^{3/2},\qquad
           A_*^2-A^2\sim D_u(\theta-u)^{5/2}
                     \qquad(\theta\downarrow u).
\]
All unrestricted near-optimal two-means fits have squared overlap $\alpha_*+o_p(1)$, asymptotically equal proportions, centers $\bar X\pm A_*q+o_p(1)$ and $\bar X^\top q=o_p(1)$. Their conditional excess test loss is
\[
         u^2+(A_*-a(\theta\alpha_*))^2
                    +a(\theta)^2-a(\theta\alpha_*)^2+o_p(1).
\]
Orient the direction to have nonnegative inner product with $v_*$. Assign the plus sign to the center farther in this direction. The correlations of the predicted labels with the true labels, on the sample and on a fresh observation respectively, tend to
\begin{equation}\label{eq:mixturecor}
 d_*=\E[\eta\, v_x(0,\sqrt{x}\,G+h\eta)],\qquad
             2\Phi(\sqrt{\theta\alpha_*})-1 ,
\end{equation}
where $x=\alpha_* /(1-\alpha_*)$, $h=\sqrt{\theta x}$, $v$ uses the minimizing price there and $\Phi$ denotes the standard normal distribution function. The first limit also holds for assignments achieving near-optimal gain with the centers.
\end{theorem}

\lead{Relation to results on fields.}
At a fixed population overlap this absolute maximum is a Gaussian sign and sphere optimization with an iid row field. Closely related value calculations are available in \citet[Proposition~5.1]{alihop} and \citet[Theorems~5.1 and 5.7]{zhoucritical}. In particular the latter gives a zero-temperature variational formula with magnetizations at finitely many Bernoulli types. One can approximate the Gaussian part of the field by normalized sums of independent signs. Changing fields costs at most their mean absolute discrepancy, and a finite field adds a linear term in the type magnetizations. We make no priority claim for the value by itself. For related small-field powers in the SK model see \citet[Theorem~3]{peisk}. Here we use the shape of the optimizing price to prove balance with movable centers, the label and test laws for all near optima and the prediction budgets needed for an algorithm without labels.

A matrix-product algorithm will attain these limits in Section~\ref{sec:mixtureamp}. The statistical statement itself applies to arbitrary selection of near-global optima.

\subsection{A Gaussian mixture for the curvature}\label{sec:hopmixture}

The same feature of the scalar equation controls the balance of the clusters and the dependence on population overlap. It holds for any admissible price.

\begin{lemma}\label{lem:curvaturemixture}
At each $t<1$ and for each admissible coefficient there is a probability measure $\pi_t$ on $(0,\infty)$ with finite square-root moment such that
\begin{equation}\label{eq:curvaturemixture}
   v(t,y)=\frac12\int_t^1\gamma+
                 \int \E|y+\sqrt V G|\,\pi_t(\dd V).
\end{equation}
In particular $v_{yyyy}(t,0)<0$.
\end{lemma}

\textit{Proof.}
First use a step coefficient and smooth the terminal absolute value by an independent centered Gaussian of positive variance. Use reversed time $h$, spatial variable $s=y^2/2$ and functions
\[
 p(h,s)=v_{yy},\qquad w(h,s)=v_y/y=\int_0^1 p(h,r^2s)\dd r,\qquad D=2s w.
\]
Evenness makes these smooth through zero. Direct differentiation gives
\[
      p_h=s p_{ss}+\tfrac12 p_s+\gamma(p^2+D p_s),\qquad D_s=p+w .
\]
Here $\gamma$ is evaluated at the corresponding original time. We claim $(-1)^l\partial_s^l p\ge0$ for every $l\ge0$. At $h=0$ the curvature is a positive multiple of a decaying exponential in $s$. For $l=0$ use convexity. For $l\ge1$ differentiate the equation $l$ times and multiply by $(-1)^l$. Put $P=(-1)^l\partial_s^l p$. The terms containing $P$ or its derivatives are
\[
       s P_{ss}+(l+1/2+\gamma D)P_s+
                               \gamma(2p+lD_s)P .
\]
All the remaining terms are nonnegative by induction. For a term from $D p_s$ with $i\ge2$ derivatives on $D$, the signs are $(-1)^{i-1}$ and $(-1)^{l+1-i}$ by $D_s=p+w$.

The minimum principle applies on each time step including $s=0$, where the second-order term vanishes and the drift is inward. In detail all the spatial derivatives of positive order in $y$ needed at this stage are bounded uniformly in time for the fixed smoothing and step approximation. In the heat recursion this follows by differentiating the exponential and bounding each derivative in absolute value by a constant times the same exponential before convolution, or directly for a zero coefficient. Taylor expansion at zero then bounds the derivatives in $s$ there, and those of order at least one tend uniformly to zero at infinity by $\partial_s=y^{-1}\partial_y$. Multiply $P$ by a decaying time exponential making its potential strictly negative. A negative minimum on a closed time step starting with nonnegative data is attained at finite $s$, with nonnegative contribution from the spatial derivatives, including at zero. The equation forces positive time derivative, a contradiction. This completes the induction.

For fixed $t<1$ first send the smoothing to zero and then approximate a general coefficient in $L^1$. The values converge locally uniformly by the control formula. The curvature inequalities pass distributionally on $s>0$ by the smooth coordinate change there and hence pointwise by interior spatial regularity. Thus $p$ is completely monotone. By Bernstein's theorem \citep[Theorem~1.4]{bernfunc}, $p(s)$ is a positive mixture of $e^{-a s}$, $a\ge0$. Its integral as a function of $y$ is two, so $a=0$ has no mass. Normalizing each Gaussian and writing $V=1/a$ expresses $v_{yy}/2$ as a mixture of probability densities with a mixing probability $\pi_t$. Moreover $p_s(0)=v_{yyyy}(t,0)<0$ by the representation, monotone convergence of the difference quotient, and smoothness.

As $y\to+\infty$, $v(t,y)-y\to\frac12\int_t^1\gamma$. Indeed the constant positive sign gives the lower bound. In the control formula replacing the terminal absolute value by its positive linear branch costs uniformly $o(1)$ as the integrated drift is bounded. Consequently $\int_0^\infty y v_{yy}(t,y)\dd y=v(t,0)-\frac12\int_t^1\gamma$ by integrating the slope deficit. This proves the moment assertion. Equality of the curvature, symmetry and the common asymptote prove~\eqref{eq:curvaturemixture}.\fin

\subsection{Why equal proportions are forced}

The law at the unshifted optimum is symmetric. To exclude other optima we must allow the bisector of the two centers to move.

\begin{lemma}\label{lem:twooffset}
Suppose $Z$ has a positive smooth symmetric log-concave density $f$ on the line that is strictly decreasing on the positive half-line. Let $H=Z+h\eta$ for an independent fair sign and any $h\ge0$. For $z>0$,
\[
               \E|H+z|\ \E\operatorname{sign}(H+z)<z .
\]
\end{lemma}

\textit{Proof.}
Put $p(t)=\PP(Z>t)$ and $I(t)=\int_t^\infty p$. The ratio $p/f$ is nonincreasing by integrating $f(t+r)/f(t)$ in $r\ge0$. Thus $p$ is log-concave and $I(t)\le p(t)^2/f(t)$. Write $m=\E\operatorname{sign}(H+z)$.
If $z\ge h$ take $l=z-h$, $r=z+h$. Then $m=1-p(l)-p(r)<2zf(0)$ and $\E|H+z|=z+I(l)+I(r)$. Since $I(t)\le p(t)/(2f(0))$ for $t\ge0$, this gives the claim.
If $h>z$ put $l=h-z$, $r=h+z$. Now $m=p(l)-p(r)<2zf(l)$ and $\E|H+z|=z+l+I(l)+I(r)$. But
\[
  2 f(l)\{l+I(l)+I(r)\}
          \le 1-2p(l)+2p(l)(p(l)+p(r))\le1-m .
\]
Here $l f(l)\le1/2-p(l)$ and $p(r)/f(r)\le p(l)/f(l)$. This proves the lemma.\fin

At fixed $\alpha<1$ the sign score for a limiting projection, in the units of Section~\ref{sec:hopfield}, uses $T=(S-m)/s$ with $m=\E S\in[0,1)$ and $s=\sqrt{1-m^2}$. Symmetry covers the opposite orientation. By~\eqref{eq:square}, the score $\E TY$ for $Y=W+B_1+U$ is at most $(u^2\int 1/R+c)/2+L(m)$ in the infimal limit, where
\[
 L(m)=\sup_{\E S=m,\,S=\pm1}
 \left\{\frac{\E S(W+B_1)}s+
     \frac1{2s^2}\int_0^1\gamma(t)(\E S_t^2-m^2)\dd t\right\}.
\]
At $m=0$ this bound is exactly $F_\theta(x)$ by the symmetric optimizer. Incorporate $\sqrt{x}G$ in a preceding Brownian interval of length $x$ with coefficient zero. Use the coefficient $\gamma/\sqrt{1-m^2}$ on the remaining piece, calling the resulting coefficient $\beta$ and its value function $V$. The starting point at the beginning of this longer interval is $z+h\eta$, with $z$ chosen so the terminal sign has expectation $m$. We use $V(0,\cdot)$ at this earlier start. Its spatial derivative increases strictly from $-1$ to one, so $z>0$ exists uniquely.

By the control formula the constrained supremum in $L$ equals $(\E V(0,z+h\eta)-mz)/s-m^2\int\gamma/(2s^2)$ since the maximizing sign has this mean. Write $X_{\rm end}$ for the terminal diffusion. Differentiation gives
\[
 s^3 L'(m)=-z+m\left(\E|X_{\rm end}|-\int\beta\right).
\]
Indeed the derivative in the scale $1/s$ of the optimized numerator is $\int\gamma\E S_t^2/2$, and $\E|X_{\rm end}|=mz+\E S(W+B_1)+\int\beta\E S_t^2$. Differentiation of the optimized sign value with respect to the coefficient scale follows by sandwiching at the optimizer for the two scales, exactly as in the proof of~\eqref{eq:hopmin}. The multiplier term cancels since the optimizing mean is prescribed. More explicitly the multiplier minimizes $\E V(0,z+h\eta)-mz$ with $z$ locally bounded and continuous by gradient stability, so the same sandwich argument applies to its minimum. By the optimizing control formula
\[
       \E|X_{\rm end}|-\int\beta
                          \le \E V(0,z+h\eta)-\tfrac12\int\beta .
\]
By Lemma~\ref{lem:curvaturemixture} on the longer interval the right side is $\E|Z+h\eta+z|$ for density $f=V_{yy}(0,\cdot)/2$, and $m=\E\operatorname{sign}(Z+h\eta+z)$. This density is strictly decreasing on the positive half-line by the mixture representation. It is log-concave since $-(\log V_{yy})_y/2$ is nondecreasing by the spatial estimate $z_B\ge0$ in the notation of \citet[Section~4]{rounds} following \citet[Section~3]{chenzero}, applied to the equation with zero spatial start independently of the actual starting distribution. More explicitly rescale to unit time and approximate the coefficient in $L^1$ by positive nondecreasing step functions. Apply $z_B=J+m\ge0$ inside the first step, let time decrease to zero and use derivative stability. Log-concavity passes to pointwise limits. Lemma~\ref{lem:twooffset} gives strict negativity.

This proves a strict loss at every positive imbalance using the single price. The same lemma directly gives balance for the population and at overlap one. Indeed at a positive displacement $z$ of the bisector from the mean, optimizing the symmetric distance of the centers from the bisector gives gain $(\E|H+z|)^2-z^2$, strictly decreasing in $z$. There is no benefit from a common perpendicular offset in the population. 
\lead{From signs to centers.}
In this paragraph $h$ denotes the empirical standardized score. For any two centers take $q$ oriented from the minus center to the plus center, with any allowed choice if they coincide. Let $S_i$ be any assignment with empirical mean $m$, reversing orientation and signs for the following calculation if $m<0$. Put $a=\sqrt{1-m^2}$ and write $h=n^{-1}\sum_i (S_i-m)X_i^\top q/a$ and $p_s=(1+sm)/2$. Completing the square, for two nonempty assigned groups the gain evaluated with these assignments and centers $c_s$ is exactly
\[
  \|\bar X\|^2+h^2-
     \sum_{s=\pm1} p_s\left\|c_s-\bar X-\frac{s-m}{a}h q\right\|^2 .
\]
Indeed the centers have the same component perpendicular to $q$. A one-cluster assignment gives at most $\|\bar X\|^2$. In all cases $\|\bar X\|^2\to u^2$ in probability. For means bounded away from $\pm1$ pass to joint weak limits of marks, residual scores and assigned signs. The Gaussian operator bound gives uniform integrability of first moments. Thus $|h|\le B_\theta(\alpha)+o_p(1)$, with strict limiting loss for nonzero limiting imbalance.

If the smaller proportion tends to zero the mark contribution to $h$ vanishes by Cauchy--Schwarz and uniform integrability of empirical mark squares. The residual contribution is at most $u\sqrt{1-\alpha}+o_p(1)$. Indeed every submatrix of $o(n)$ residual rows has operator norm at most $(u+o_p(1))\sqrt n$ simultaneously. Use the Gaussian norm tail above $\sqrt d+\sqrt{|I|}$ for each row set $I$ and the union bound over $\exp(o(n))$ choices, letting a deterministic fraction decrease slowly. The centering term is $O_p(\sqrt{|I|/n})$. This bound is strictly suboptimal because a fair independent displacement $\pm u$ available initially yields $\E|W+B_1\pm u|>u$. At overlap one the mark alone gives positive gain over the sample mean.

Conversely the absolute optimum has symmetric limiting projection law with mean zero by Section~\ref{sec:hopfield}. Use the centers $\bar X\pm B_\theta(\alpha)q$ and assign to the nearer center. This attains the stated gain. Uniformity follows by a finite net in $(\sqrt\alpha,\sqrt{1-\alpha})$ since both the absolute and optimized standardized sign scores are Lipschitz in these coefficients with constant at most $2\|\mat\|_{\op}/\sqrt n$. The gain is the squared standardized optimum plus $\|\bar X\|^2$ by the completed square above.

Consequently, once uniqueness of the maximizing overlap is proved, near-optimal fits must have $m=o_p(1)$, zero limiting square penalty and $h=A_*+o_p(1)$ by orientation. They attain the absolute optimum, so the marked law gives $\bar X^\top q=o_p(1)$ and the training correlation in~\eqref{eq:mixturecor}. The limiting score has no mass at zero. A positive fraction of assignment changes would cost a fixed amount in absolute score. On a fresh row the bisector tends to zero along $q$ and the conditional loss is
\[
 d+\theta+u^2+A_*^2-2 A_* a(\theta\alpha_*)+o_p(1).
\]
Replacing the centers by their approximants here costs $o_p(1)$ by the bounded norms and bounded projected first moments. Subtract $d+\theta-a(\theta)^2$, since $a$ increases and the population bisector is centered. The fresh sign formula follows from the one-dimensional Gaussian noise.

\subsection{The unique maximizing overlap}

The variance mixture in Lemma~\ref{lem:curvaturemixture} has $V\le 1-t$ almost surely. Indeed from $y>0$ the expected terminal sign equals the probability of not hitting zero. Up to the first hit the drift is nonnegative, so this probability is at least $2\Phi(y/\sqrt{1-t})-1$. The mixture representation for the slope would violate this inequality for large $y$ if a positive mass had variance bounded strictly above $1-t$, by Gaussian tail comparison.

Return to $h=\sqrt{\theta x}$. For each finite price objective, multiply by $\sqrt{1-\alpha}$ and use $x=\alpha/(1-\alpha)$. The result has the form
\[
   C\sqrt{1-\alpha}+\int\E\left|\sqrt{V+(1-V)\alpha}\,G
                            +\sqrt{\theta\alpha}\right|\pi_0(\dd V),
       \qquad C=(u^2\int 1/R+R_0)/2\ge u .
\]
Each term inside the integral is concave in $\alpha$. In fact with $\sigma^2=V+(1-V)\alpha$ and $r=\sqrt{\theta\alpha}$, twice its derivative is
\[
      (1-V)\,\frac{2}{\sigma}\phi(r/\sigma)
                        +\theta\,\frac{2\Phi(r/\sigma)-1}{r}
\]
where $\phi$ is the standard normal density, with the continuous interpretation for zero $r$. Both terms are nonincreasing since $\sigma$ and $r/\sigma$ increase and the second quotient is $2\int_0^1\phi(tr/\sigma)\dd t/\sigma$. Thus the infimum is strictly concave, by the common strictly concave summand $u\sqrt{1-\alpha}$. It is continuous at one by testing a fixed price for the upper bound and zero displacement for the lower. The derivative is negative near one since the integral terms have uniformly bounded derivatives on $[1/2,1)$.

By~\eqref{eq:binaryresponse}, for $0\le\alpha<1$,
\[
        2\sqrt{1-\alpha}\,B_\theta'(\alpha)
               =\theta d_x/h-u^2/R_0 .
\]
At zero the right side is $(\theta-u)j_*$. This proves the threshold and unique maximizer. At $\theta>u$ the maximizing price satisfies
\begin{equation}\label{eq:mixstation}
           \theta d_x/h=u^2/R_0,\qquad
              A_*=\sqrt{1+x}\,u^2/c.
\end{equation}
In particular at the optimum the gap in the support of the limiting empirical projection law again has half-width $u^2/A_*$.

Finally let $\theta\downarrow u$. Then $x\to0$ and $b\to0$ by uniqueness and continuity. Indeed a positive limit of $b$ would make the centered price flat on an initial interval, contrary to full contact and strict increase of the heat moment there. On the initial interval, $X_t$ has law $\sqrt{x+t}\,G+h\eta$. Taylor expansion using derivative stability on a common prefix, $M'=\E v_{xxx}^2$ and $\Gamma(0)=\int_0^b tM'(t)\dd t$ gives
\[
    \Gamma(0)\sim j_*^2(1+\theta)x,\qquad
    M'(t)=(l_*^2+o(1))\big((1+\theta)x+t\big),\qquad
    (1+\theta)x\sim \frac{l_*^2 b^3}{3j_*^2}.
\]
Here $0\le t<b$ and the last equivalent follows by integrating $tM'(t)$. In computing $M(b)-j_x^2$ the new shift $h\eta$ divided by $\sqrt b$ vanishes, so $M(b)-j_x^2\sim l_*^2 b^2/2$. Indeed $j(b)=j_x$ and subtracting $v_{xx}(b,0)$ from $v_{xx}(b,X_b)$ and dividing by $b$ gives $-l_*G^2/2$ in $L^2$ on the displayed coupling. Taylor expansion gives $d_x/h=j_x+O(h^2)$ by the uniform fourth derivative bound. Thus the correction is $o(b^2)$, and~\eqref{eq:mixstation} yields $\theta-u\sim u l_*^2 b^2/(4j_*^2)$ since $\theta d_x/h=u\sqrt{M(b)}$. Since now $\alpha=x/(1+x)$ we obtain $K_u$. The derivative of $A_*^2$ in $\theta$ is $\alpha_* F_\theta(x)d_x/h$ by~\eqref{eq:binaryresponse}, yielding $D_u$ by integration. In particular the training and fresh label correlations are asymptotic to $j_*\sqrt{uK_u}(\theta-u)^{3/4}$ and $a_0\sqrt{uK_u}(\theta-u)^{3/4}$, respectively. This proves Theorem~\ref{th:twopop}.\fin

\subsection{When taking signs of the leading principal component wins}\label{sec:mixturepca}

There is a reversal between weak and strong signals. This comparison needs no implementation of the price optimization to choose the competing estimator. Let PCA mean taking signs of projections on the leading sample right singular vector, at threshold zero. We align each estimated direction with the population axis when evaluating label correlations, as in Section~\ref{sec:twopop}.

\begin{corollary}\label{cor:pcasplit}
At every fixed $u>0$, PCA has strictly higher correlation with the hidden labels, both in the sample and on fresh data, than every asymptotically optimal empirical two-means fit for $\theta$ sufficiently close to $u$ from above. The two-means advantage over guessing is a vanishing fraction of the PCA advantage as $\theta\downarrow u$. For all sufficiently large fixed $\theta$, the two comparisons reverse. The same statements hold for signs maximizing the posterior probability of the \emph{entire} label vector under the spherical prior, using their fitted absolute-projection direction on fresh data.
\end{corollary}

\textit{Proof.}
For $\theta>u$, the right and left squared overlaps with the planted directions $v_*,\eta/\sqrt n$ converge to
\[
      \rho=\frac{1-u^2/\theta^2}{1+u^2/\theta},\qquad
             \rho'=\frac{1-u^2/\theta^2}{1+1/\theta}
\]
by the rectangular spike calculation \citep[Section~3.1]{bgn}. The orientations agree. In fact the largest singular value of $\mat/\sqrt n$ as a function of the spike amplitude $s=\sqrt\theta$ is convex, with derivative the product of the two signed overlaps at simplicity. Its limit $\sqrt{(s^2+1)(s^2+u^2)}/s$ has positive derivative above threshold. Difference quotients at fixed nearby amplitudes give a positive product with high probability. Conditional on the label vector the law is invariant under rotations fixing it. Thus the leading left vector with entries multiplied by $\sqrt n\,\eta_i$ has empirical limit $\N(\sqrt{\rho'},1-\rho')$ by normalizing a projected Gaussian. Both label correlations for PCA are therefore
\[
                 2\Phi(\sqrt{\theta\rho})-1,
\]
since $\rho'/(1-\rho')=\theta\rho$.

For whole-vector posterior maximization at $\theta>0$, a proposed label vector $s$ has posterior probability proportional to $\E_v\exp(\sqrt\theta\,v^\top\mat^\top s)$ with $v$ uniform on the sphere. This increases strictly with $\|\mat^\top s\|$ by symmetry. Thus its direction is an absolute maximizer, and its signs are projection signs up to ties. The marked law in the proof of Theorem~\ref{th:twopop} gives the same limiting label correlations as for two-means. The finite-sample partition objectives differ. In particular this posterior mode optimizes the probability of getting every sign correct, a different loss from that of separate decisions.

Writing $\delta=\theta-u\downarrow0$ after the dimension limit, the squared overlaps obey
\[
         \rho\sim\frac{2\delta}{u(1+u)},\qquad
                     \alpha_*\sim K_u\delta^{3/2}.
\]
Thus the PCA label correlations are asymptotic to $a_0\sqrt{2/(1+u)}\,\delta^{1/2}$, whereas the two-means correlations have order $\delta^{3/4}$. Since the advantage over guessing is half the correlation this proves the first comparison. Both error rates tend to $1/2$.

For large $\theta$ we have
\[
             \sqrt{\theta+u^2}\le A_*
                  \le a(\theta\alpha_*)+u\sqrt{1-\alpha_*}.
\]
The lower bound tests the true signs in the absolute maximum, since $\|\mat^\top\eta\|^2/n^2\to\theta+u^2$. The upper bound is the Gaussian plus mark score and the norm bound on the displacement. Thus $\alpha_*\to1$. In this range $a(\theta\alpha_*)=\sqrt{\theta\alpha_*}+O(e^{-\theta/4})$ by Gaussian tails. Equality up to this error in the planar Cauchy--Schwarz bound for the unit vector $(\sqrt{\alpha_*},\sqrt{1-\alpha_*})$ against $(\sqrt\theta,u)$ forces
\[
      \alpha_*=\frac{\theta}{\theta+u^2}+O(e^{-\theta/8})>\rho
\]
for sufficiently large $\theta$. This proves the fresh-label comparison. The training correlation $d_*$ is at least $2\Phi(\sqrt{\theta\alpha_*})-1$ by averaging the slope formula in Lemma~\ref{lem:curvaturemixture} over the Gaussian mark and using $V\le1$. This proves the training comparison too.\fin
\section{An algorithm without the labels or the population direction}\label{sec:mixtureamp}

\begin{theorem}\label{th:twoprod}
In Theorem~\ref{th:twopop}, a randomized algorithm with just the data and fixed parameters can attain all the assertions about the global fit to any fixed accuracy with probability tending to one, up to a common interchange of the labels. It uses $O(1)$ matrix-vector products below and at the threshold, and $O(\log d)$ above, with $O(nd)$ arithmetic work per product including all other work. The constants can depend on $u,\theta$ and accuracy.
\end{theorem}

We use approximate message passing (AMP), with the Gaussian conditioning method of \citet{bayatimp}. For AMP in mixture inference see for example \citet{lesieurcluster}. Our nonlinear function targets the empirical two-means objective. We give the state evolution proof because we will need the entire transcript before passing to a different product algorithm.

The case $\theta\le u$ follows by coupling the null construction to $Z$ and $Z+\sqrt\theta\,\eta v_*^\top$. Use the fixed-accuracy marked construction of Section~\ref{sec:hidread} with constant mark and the centered prediction from~\eqref{eq:fieldU}. Use isotropic auxiliary vectors for any initial right directions. Use the uniform prior for the argument by right equivariance. Both $v_*$ and the labels are independent of the ideal requests, giving $o_p(\sqrt n)$ errors for each actual product by induction. The optimal score equals the null score.

For $\theta>u$ write $x,h,b,R_0,d_x$ for the quantities at the maximizing overlap. Let
\begin{equation}\label{eq:ampdenoise}
      l=\sqrt{x+b},\qquad f(z)=v_x(b,lz),\qquad
      r_*=\sqrt{x}/l .
\end{equation}
This $f$ is odd, bounded and strictly increasing, with positive derivative strictly decreasing on the positive half-line by Lemma~\ref{lem:curvaturemixture}. It has bounded derivatives of each fixed positive order. We first suppose we have an independent unit initialization $q_0$ with $v_*^\top q_0\to r_0\in(0,1)$, conditional on the population direction. We will obtain such an initialization to vanishing error by a sample split.

\lead{The initial iteration.}
Use $q_i$ for the successive right vectors. The following scalar recursion specifies all coefficients. For $i\ge0$ put
\begin{align*}
  m_i&=\sqrt\theta\,r_i,\qquad W_i=m_i\eta+G_i,\quad
  d_i=\E[\eta f(W_i)],\quad L_i=\E f'(W_i),\\
  D_i&=\sqrt{\theta d_i^2+u^2\E f(W_i)^2},\qquad
  r_{i+1}=\sqrt\theta\,d_i/D_i .
\end{align*}
Here the $G_i$ are jointly Gaussian with standard normal marginals, independent of $\eta$, with correlations $C_{ij}$ specified by
\begin{align}
   C_{00}&=1,\qquad C_{0,i+1}=r_0 r_{i+1},\notag\\
   C_{i+1,j+1}&=r_{i+1}r_{j+1}+
                   u^2\E[f(W_i)f(W_j)]/(D_i D_j).
 \label{eq:ampcorr}
\end{align}
Using $f$ entrywise, perform the steps
\begin{equation}\label{eq:ampstep}
  y_i=\mat q_i-\frac{u^2}{D_{i-1}} f(y_{i-1}),\qquad
  q_{i+1}=\frac{\mat^\top f(y_i)/n-L_iq_i}{D_i}
\end{equation}
omitting the previous correction at $i=0$. For every fixed number of iterations the empirical law of the labels and successive $y_i$ converges in $W_2$ to that of the label and successive $W_i$, and $q_i^\top q_j\to C_{ij}$, $v_*^\top q_i\to r_i$ in probability.

\lead{Checking the conditional calculation.}
Write $Z$ for the noise matrix with rows $Z_i^\top$ and put $A=Z/\sqrt n$, $H_i=f(y_i)/\sqrt n$. Condition also on the labels, direction and independent initialization for analysis. Use $Q,H$ for the matrices of all earlier forward and transpose requests, respectively. At each stage the still unobserved block $P_H^\perp A P_Q^\perp$ has the projected independent Gaussian law. The right vectors $q_0,v_*$ have limiting Gram with correlation $r_0$. Write
\[
                \zeta_i=D_i q_{i+1}-\sqrt\theta\, d_i v_*,
               \qquad P_{ij}=\E f(W_i)f(W_j).
\]
We prove simultaneously that the $\zeta_i$ have limiting Gram $u^2 P$ and vanishing inner products with $q_0,v_*$. This gives exactly~\eqref{eq:ampcorr}. All Gram matrices inverted below are positive definite in the fixed-step limit. Inductively a positive definite $C$ gives a positive definite $P$, since the Gaussian inputs have full joint support and $f$ is nonconstant. The orthogonal right innovations in turn give positive definiteness of $C$ at the next step. These statements concern fixed prefixes only.

Just before the forward request $q_i$, take $Q=(q_j)_{j<i}$ and $H=(H_j)_{j<i}$. Regress $q_i$ on $Q$ with residual $q^\perp$ and coefficients $a_j$. The conditional reply is
\[
    A q_i=\sum_{j<i}a_j A q_j+
            H(H^\top H)^{-1}(A^\top H)^\top q^\perp+
           P_H^\perp g\,\|q^\perp\|/\sqrt n
\]
with $g$ fresh standard normal. Use $A^\top H_j=\zeta_j+L_j q_j+o_p(1)$ by the transpose update and the empirical limit for the label moment. Thus, in probability up to $o(1)$, the inner product at index $j<i$ of the middle coefficient vector before inversion is
\[
                  u^2\left(P_{j,i-1}/D_{i-1}
                    -\sum_{1\le k<i} a_k P_{j,k-1}/D_{k-1}\right).
\]
The middle term therefore cancels precisely the corrections when writing $Aq_j$ and $Aq_i$ in terms of the centered $y_j,y_i$ divided by $\sqrt n$. The fresh projection may be removed at error $o_p(1)$ in norm. This gives the Gaussian regression for $G_i$ with covariance $C$ and proves the left empirical assertion by conditional sampling. Empty previous blocks give the initial step. Equivalently couple to fresh independent Gaussian arrays step by step. The errors in empirical root mean square tend to zero by the finite Gram bounds and Lipschitz continuity.

For the transpose request retain $H$ as before, append $q_i$ to $Q$ and regress $H_i$ on $H$ with coefficients $a'_j$ and residual $H^\perp_i$. Now
\[
  A^\top H_i=\sum_{j<i}a'_j A^\top H_j+
         Q(Q^\top Q)^{-1}(AQ)^\top H^\perp_i+
                    P_Q^\perp g'\,\|H^\perp_i\|/\sqrt n .
\]
All prior corrections in $AQ$ are orthogonal to this residual, and $\E G_k f(W_j)=C_{kj}L_j$ by Gaussian integration by parts. Hence the middle term is $L_i q_i-\sum_{j<i}a'_j L_j q_j+o_p(1)$. Subtracting leaves the same regression of $\zeta_i$ on its predecessors with the fresh right innovation of squared norm $u^2\|H_i^\perp\|^2+o_p(1)$. Its inner products with $v_*,q_0$ and all earlier $\zeta_j$ vanish in probability. This proves the induction.

\lead{Why this particular nonlinear function.}
For $W=r_*\sqrt\theta\,\eta+G$, the law of $l W$ is that of $X_b$. The first contact and the stationarity equation~\eqref{eq:mixstation} give
\begin{equation}\label{eq:margamp}
 \E\eta f(W)=d_x,\quad
 \E f(W)^2=bu^2/R_0^2,\quad
 D_*=\sqrt{\theta d_x^2+u^2\E f(W)^2}=u^2 l/R_0,\quad
          \sqrt\theta\,d_x/D_*=r_*.
\end{equation}
The correlation recursion is attracted to this point from every $r_0\in(0,1)$. To see this put $m=\sqrt\theta\,r>0$, $D(m)=\E f(m+G)$ and $Q(m)=\E f(m+G)^2$. Then $D(m)/m$ decreases strictly since $D'(m)=\E f'(m+G)$ decreases strictly by the stochastic increase of $|G+m|$. Also $Q(m)$ increases strictly. The ratio of the next correlation to $r$ therefore decreases strictly. The correlation update itself increases. Indeed $D(m)/\sqrt{Q(m)}$ increases since
\[
     \E[f(m+G) f'(m+G)]\le D(m)\E f'(m+G).
\]
Condition on $|m+G|=z$. The first factor has conditional mean $f(z)\tanh(mz)$ increasing in $z$, while the second decreases. Use $Q>D^2$ to get strict increase. These monotonicities prove attraction.

Successive right vectors also approach one another. The adjacent correlations are nonnegative by induction in~\eqref{eq:ampcorr}, using positive association of two Gaussian variables of nonnegative correlation conditional on the label. Their update maps converge uniformly on $[0,1]$ to
\[
         \mathcal C(t)=r_*^2+
                 (u^2/D_*^2)\E f(m_*\eta+G)f(m_*\eta+G'),
       \qquad m_*=\sqrt\theta\,r_*,
\]
where $\E GG'=t$ for standard jointly normal variables independent of $\eta$. The map is increasing and strictly convex by the Hermite expansion of the shifted nonaffine function conditionally on $\eta$. It fixes one, and
\[
            \mathcal C'(1)=u^2 l^2 M(b)/D_*^2=1 .
\]
This follows by Gaussian differentiation and bounded derivatives. Strict convexity yields $\mathcal C(t)>t$ for $0\le t<1$. Taking the lower limit in the adjacent recursion now forces convergence to one. Thus also the adjacent $f(y_i)$ agree up to arbitrarily small empirical root mean square error for sufficiently large fixed $i$ in the dimension limit.

It follows that the last forward request, normalized to a unit right vector $\bar q_i$, gives
\begin{equation}\label{eq:ampmark}
         l \mat\bar q_i\ \simeq\
                     l y_i+R_0 f(y_i).
\end{equation}
Here $\simeq$ means error tending to zero in empirical root mean square in the successive limits of dimension then iteration count, in probability. The observed $l y_i$ converges in empirical law jointly with the labels to $X_b$. Thus the first block of the optimal projection, including the entire displacement $R_0 b_b$ known at contact, is available. The unit derivative in the adjacent recursion explains why we used a two-limit statement without a uniform geometric rate.

\lead{Completing the projection.}
The rest of the optimal path is independent of the label given $X_b$ in its starting information. On the ideal experiment split $[b,1]$ into $K$ intervals of length $\Delta=(1-b)/K$. Write $G'_j$ for the Brownian increments divided by $\sqrt\Delta$ and
\[
        D_j'=\int_{b+(j-1)\Delta}^{b+j\Delta} R\,\dd b_t
                 \qquad (1\le j\le K).
\]
These martingale differences have squared norms $u^2\Delta$. Each is a function of the mark $X_b$, the Gaussian increments through step $j$ and independent bridges through that step. Its conditional mean before the step is zero. The ideal target before division by $\sqrt{1+x}$ is
\[
                   X_b+R_0 b_b+\sum_{j=1}^K(\sqrt\Delta G'_j+D'_j).
\]
We may omit $D'_K$ for error $u\sqrt\Delta$ in root mean square. Approximate each $D'_j/(u\sqrt\Delta)$ by bounded Lipschitz functions using finitely many Gaussian coins and preserving conditional mean zero by subtracting its average over the last increment and fresh coins. This changes the approximation error by at most a factor of two. One may use finite sums of products of bounded piecewise linear functions of the earlier and the new inputs, centering just the latter. Normalize in $L^2$ to one. Denote the resulting functions by $h_j$. They do not use the label.

To implement the construction retain the forward and transpose query spaces from~\eqref{eq:ampstep}. In the first new step take a fresh uniform right direction $V_1$ off the previous forward space and read $g_1=\mat V_1$. For $2\le j\le K$, evaluate $h_{j-1}$ rowwise using the mark $l y_i$, the already observed $g_1,\ldots,g_{j-1}$ and independent coins. Project off the previous left queries and normalize to a unit left vector $H'_j$. Take $V_j$ to be the unit direction of $\mat^\top H'_j$ projected off the previous forward space. Read
\[
                      g_j=\mat V_j-\sqrt d\,H'_j .
\]
Always include the new requests in the corresponding spaces. Return the unit vector
\begin{equation}\label{eq:finalamp}
             \frac{l\bar q_i+\sqrt\Delta\sum_{j=1}^K V_j}{\sqrt{1+x}} .
\end{equation}

For clarity we check that neither hidden variable invalidates this continuation. Fix $K$, the approximating functions and $i$, and first take the dimension limit. The initial $g_1$ agrees with a fresh standard normal vector to $o_p(1)$ in empirical root mean square. Its right input has vanishing overlap with $v_*$ and with the bounded list of earlier transpose replies divided by $\sqrt n$, by conditional uniformity. The unexposed Gaussian block contributes only a projection off finitely many left directions. At step $j$ the last fresh normal and coins in $h_{j-1}$ give vanishing empirical inner products with the labels and all earlier left queries in empirical units. Indeed replace the inputs inductively by their ideal fresh arrays using Lipschitz continuity. Conditional centering in the last fresh inputs gives the claim by bounded conditional variance. The earlier inputs can include all of the initial transcript, including the latent labels in the analysis. All earlier left queries were chosen before this fresh normal. The empirical norm of the evaluated function tends to its norm for mark $l W_i$ in the scalar experiment, tending to one as $i$ grows. In particular it is bounded away from zero for large fixed $i$.

After projecting off the earlier right space, $\mat^\top H'_j$ is therefore a projected fresh standard normal vector plus $o_p(\sqrt n)$ in norm. Here the signal term is negligible because $\eta^\top H'_j=o_p(\sqrt n)$, and the remaining noise block is unexposed. Thus $V_j$ has $o_p(1)$ inner product with $v_*$ and each earlier transpose reply divided by $\sqrt n$. In the next forward product the newly exposed component along $H'_j$ has length $\sqrt d+o_p(\sqrt n)$, the projection on the preceding left space has norm $o_p(\sqrt n)$ by the finite Gram bounds and the remaining Gaussian vector can again be taken fresh to the required accuracy. These calculations use the conditional law of the projected block, so the part of the transpose reply along earlier \emph{right} directions need not be small. It is removed by projection. The left Gram bounds follow from the fixed-prefix induction and orthogonalization of all new left queries. This proves the continuation by induction.

Consequently~\eqref{eq:ampmark} and~\eqref{eq:finalamp} approximate the desired joint law as closely as wanted, by first choosing $K$ sufficiently large, then the approximations, then $i$ sufficiently large and finally the dimension large. There is no need to evaluate a differential equation on each row. For these fixed choices approximate $f$ uniformly by a bounded piecewise linear function and the scalar coefficients by fixed constants to sufficient accuracy. All operations are continuous in these perturbations in the normalized norms on the high-probability bounded operator and nondegenerate Gram events. This follows by finite induction using the Lipschitz constants and lower bounds on normalization denominators. Use independent uniform fallback directions in degeneracies.

\lead{Starting independently from a reused sample.}
Reserve a small fraction $\beta>0$ of the rows so the remaining main sample has $u_1=u/\sqrt{1-\beta}<\theta$. Use the preceding algorithm with parameters for the main sample. Its independent initialization can be simulated even though we first use the main sample to get a spectral estimate.

Find a leading unit right vector $p$ on the main sample by $O(\log d)$ products. For the analysis only, orient it so $\langle p,v_*\rangle\ge0$. Then $\langle p,v_*\rangle\to r>0$ with $r^2=(1-u_1^2/\theta^2)/(1+u_1^2/\theta)$. By \citet[Section~3.1]{bgn} the top singular value after normalization separates above the noise edge. The second is bounded by that edge up to a vanishing error by rank-one interlacing. Starting from an independent uniform vector gives initial absolute component at least $d^{-1}$ with high probability, so a sufficiently large constant times $\log d$ power iterations on the Gram matrix give vanishing direction error.

With $X_{\rm aux}$ the reserved sample of size $n_2$ and $u_2=u/\sqrt\beta$, take as $q_0$ the unit normalization of
\[
                (X_{\rm aux}^\top X_{\rm aux}/n_2-I)p .
\]
This is within $o_p(1)$ in norm before normalization of
\[
             \theta r v_*+u_2\sqrt{1+\theta r^2}\,g/\sqrt d
\]
where $g$ is standard Gaussian independent of the main sample and its initialization coins. Indeed on $\operatorname{span}(p,v_*)$ use the conditional law of large numbers in two dimensions. On its orthogonal complement, condition further on $X_{\rm aux}p$ and $X_{\rm aux}v_*$. The other columns in an adapted basis are independent standard normal vectors, giving the stated fresh projected Gaussian with scale $\|X_{\rm aux}p\|/n_2$. Complete the two missing coordinates independently at negligible cost. Thus $r_0=\theta r/\sqrt{\theta^2 r^2+u_2^2(1+\theta r^2)}$ is available for the recursion. The small norm error is harmless for fixed steps by the preceding continuity argument. We analyze the ideal independent start without conditioning on the spectral transcript. Choosing the opposite sign reverses the initial iteration by oddness. Use odd approximations for $f$ and equivariant versions of the continuation, or run both signs and keep the larger empirical score.

It remains to send the reserved fraction to zero in the accuracy choice. The optimal absolute score is continuous in $u$ since the restricted representation scales the displacement by $u$ with its normalized budget fixed, uniformly over population overlaps. The main sample contributes at least its sample fraction times the achieved absolute score to the full score. Thus arbitrary fixed accuracy is possible by choosing $\beta$ small enough initially. This reasoning needs no independence of the final direction from the reserved rows. The conclusions for all near optimizers apply as well at any fixed tolerance with a sufficiently small score tolerance, by compactness of the deterministic weak limit set with marks, uniqueness at the absolute optimum, and the simultaneous almost sure weak confinement of \citet[Theorem~7]{full}. Indeed all the relevant first moments pass to these limits by the uniform second moment bound, and the limiting sign is continuous in law at the maximizing distribution because it has no mass at zero. Use the full sample mean and centers at offsets $\pm A_*q$ for the ordinary fit. Their gain is
\[
     \|\bar X\|^2-A_*^2+\frac{2A_*}n\sum_j|X_j^\top q-\bar X^\top q|,
\]
so the same tolerance argument applies to gain since the empirical projection mean tends to zero for optimal fits. This proves Theorem~\ref{th:twoprod}.\fin
\section{Fitting the clusters versus predicting their labels}\label{sec:mixbayes}

One can stop the construction in Section~\ref{sec:mixtureamp} early and obtain a strictly better classifier than any global two-means fit. This holds throughout the detectable regime. To put the size of the loss on an absolute scale we compare also to the best possible correlations with the hidden signal and with the training labels.

Recall the prediction parameters $p,\mathcal D$ of Section~\ref{sec:regions}. Throughout this section the latent signs have the original orientation. Estimates are oriented by the truth for analysis only.

\begin{theorem}[What is lost by optimizing the training objective]\label{th:mixloss}
Under the uniform prior on $v_*$, any data-based unit direction and binary assignments, using independent auxiliary randomness if desired, obey
\[
      (v_*^\top q)^2\le p+o_p(1),\qquad
      |\eta^\top s|/n\le 2\Phi(\sqrt{\theta p})-1+o_p(1).
\]
Both bounds are attained at every $v_*$, together with the same label correlation on fresh data, using $O(\log d)$ products to any fixed accuracy. The bounds also apply at fixed $v_*$ to procedures equivariant in law under right rotations.

When $\theta>u$ the unit direction at the end of the initial iteration~\eqref{eq:ampmark}, with overlap $r_*$, lies strictly between the two-means and optimal prediction directions in squared population overlap. More precisely
\[
             \alpha_*<r_*^2<p.
\]
Classify by the signs of the projections. The early direction gives the same training and fresh label correlation $2\Phi(\sqrt\theta\,r_*)-1$, strictly larger than \emph{both} correlations in~\eqref{eq:mixturecor}. All statements for the early direction mean arbitrarily close approximation by sufficiently many fixed steps after initialization, with an arbitrarily small reserved fraction.
\end{theorem}

The statistical benchmark in~\eqref{eq:bayfixed} is familiar in rank-one inference \citep{lesieurcluster,layered,lelmix}. We include a proof for this prior because the more precise comparison below keeps arbitrary data-dependent directions and labels, even when the true axis is known only up to sign.

\lead{Direct comparison.} Here $f$ still denotes the function in~\eqref{eq:ampdenoise}.
The early squared overlap $x/(x+b)$ exceeds $\alpha_*=x/(x+1)$. In~\eqref{eq:ampmark} the sign is that of $y_i$ in the limit since $f$ is odd and increasing. This gives the stated correlation on the main sample and on fresh data. For the reserved rows the change is at most twice their fraction. The parameters used on the main sample converge to those of the original problem as its fraction tends to one. The compactness and continuity proofs of Section~\ref{sec:twopop} also allow varying $u$ in a compact positive interval. In particular the first contact times converge. Any subsequential limit smaller than $b$ would give $M R^2=u^2$ within the strictly increasing initial heat interval, and a larger one would make $R$ flat past $b$. For the training correlation of a global fit,
\[
       d_*=\E\eta\,v_x(b,X_b)
           =\E\tanh(\sqrt\theta\, r_* W) f(W),
                \qquad W=\sqrt\theta\, r_*\eta+G .
\]
This is strictly smaller than $\E|\tanh(\sqrt\theta\,r_* W)|$ since $|f|<1$.

Cauchy--Schwarz in the same display gives
$d_*^2/\E f(W)^2<\mathcal D(\theta r_*^2)$. The inequality is strict since the two increasing functions, each tending to one, cannot coincide. The approach of $f$ to one is at least as fast as a Gaussian tail by the variance bound in Section~\ref{sec:twopop}. Thus~\eqref{eq:margamp} gives $r_*^2<p$ by the crossing in~\eqref{eq:bayfixed}.

\lead{The prediction iteration.}
From now on use a different function in~\eqref{eq:ampstep}, for $\theta>u$. Use the function $f(y)=\tanh(my)$ and parameters of~\eqref{eq:ampbay}. The overlap recursion has fixed point $\sqrt p$ since $\E\eta f(Y)=a$. The same monotonicity argument gives convergence. The adjacent correlation recursion now has derivative at one
\[
            u^2\E f'(Y)^2/D^2
                 =\frac{(1-p)m^2\mathcal D'(m^2)}{a}<1
\]
by strict concavity, so the same proof applies. Define a smooth odd function $H$ on the whole line by
\[
                  H(y+\beta f(y))=f(y).
\]
This is well defined with bounded first two derivatives. We obtain an observable unit direction $e$ and vector $\widehat \eta=H(\mat e)$ with
\begin{align}
      v_*^\top e&=\sqrt p+o_p(1),&
        \eta^\top\widehat\eta/n&=a+o_p(1),\notag\\
   \Law_n(\eta,\mat e)&\longrightarrow
        \Law(\eta,Y+\beta f(Y)) \quad\text{in }W_2,&
        \|P_e^\perp\mat^\top H(\mat e)/n\|&=o_p(1).
 \label{eq:baystat}
\end{align}
As before orient both estimates by the true direction only for analysis. In the law display $\Law_n$ denotes empirical law. The limit statements can use one sequence of tolerances tending to zero sufficiently slowly.

Here $P_e^\perp=I-ee^\top$. To check~\eqref{eq:baystat}, on the main sample use the last two consecutive right vectors and the forward and transpose equations~\eqref{eq:ampstep}. They agree up to vanishing norm error, and $H$ undoes the limiting forward correction. Thus the main-sample part of $\mat^\top H(\mat e)/n$ is asymptotic to $(n_1/n)(D+\E f'(Y))e$ with $n_1$ the main sample size and with $D,f,Y,H$ for that sample. These functions and constants approach their full-sample counterparts by continuity as the reserved fraction decreases, uniformly for the functions on compact sets. The omitted rows contribute $O_p(\sqrt{\tau})$ to this vector for a reserved fraction $\tau$, by boundedness of $H$ and the operator norm. For the $W_2$ assertion one also needs that $\|\mat_{\rm aux}e\|^2/n$ vanishes as $\tau\downarrow0$. In the coupling for initialization we keep the dependence of the ideal start on the reserved rows. Here are details to control this dependence.

Condition on the main sample and on the reserved columns in the span of $v_*$ and the initial spectral direction. In that span the reserved operator norm divided by $\sqrt n$ is $O_p(\sqrt\tau)$. In the complementary right space, the only reserved row combination needed for the coupling is the one along the unit vector proportional to the reserved projection of the spectral direction. Its coordinates are those of the standard Gaussian $g$ in the initialization proof projected onto the complementary space. The ideal iterates are independent of the remaining reserved noise given the exposed information and $g$. The contribution of that remaining noise on a unit direction has norm $O_p(\sqrt\tau)$ after division by $\sqrt n$. For the one exposed combination, $g^\top q_i/\sqrt d\to0$ at each fixed $i\ge1$ from~\eqref{eq:ampcorr} since the ideal start equals $r_0 v_*+\sqrt{1-r_0^2}\,g/\sqrt d+o_p(1)$. Removing the two-dimensional component of $g$ makes negligible difference. Finally the coupled direction error is negligible by the operator bound. This proves the required order of limits.

The empirical law and the sign of $H$ prove the attainment parts of Theorem~\ref{th:mixloss}. At $p=0$ take an independent uniform direction and its projection signs.
\subsection{An information bound with auxiliary observations}\label{sec:mixKL}

We give the argument to fix the precise normalization and treatment of signs. We use the adaptive interpolation method \citep{bayadaptive,layered}. Write $V=\sqrt d\,v_*$ uniform on the sphere of radius $\sqrt d$, with independent iid fair $\eta_i$. Allow the original data at strength $t$ and two independent auxiliary standard Gaussian channels of strengths $a,b$ observing $\eta,V$, respectively. The argument names $a,b$ here denote side information strengths locally, independently of the moment $a$ in~\eqref{eq:ampbay} and the contact time $b$. These are observations with means $\sqrt{t/d}\,\eta V^\top,\sqrt a\,\eta,\sqrt b\,V$ and unit noise variance per entry. Denote by $D_n(t,a,b)$ the relative entropy of the entire observed law from independent standard noise, divided by $n$. Define
\[
  \phi(z)=\E\log\cosh(z+\sqrt z\,G)-z/2,\qquad
  \psi(z)=\tfrac12(z-\log(1+z)).
\]
We will use the upper bound
\begin{equation}\label{eq:KLupper}
 \limsup_n D_n(\theta,a,b)
     \le \max_{0\le q<1}\left\{\phi(a+\theta q)
                  +\frac{u^2}2\big(q+\log(1-q)+bq\big)\right\}.
\end{equation}
There is equality with a limit at $a=b=0$ and then $p$ is the unique maximizing $q$.

\lead{Identities for a Gaussian channel.}
Use brackets for posterior averages and superscripts $0,1,2$ for the true variables and independent posterior samples. Given the observations these are exchangeable. Write $R_\eta,R_V$ for overlaps of truth with sample one divided by $n,d$, respectively, and $q_i=\E\langle R_i\rangle$ for $i=\eta,V$. Put $u_n^2=d/n$. Differentiation gives
\begin{equation}\label{eq:mixtangent}
       2\partial_t D_n=\E\langle R_\eta R_V\rangle,\qquad
       2\partial_a D_n=q_\eta,\qquad
       2\partial_b D_n=u_n^2 q_V.
\end{equation}
Indeed for a channel with signal vector $\sqrt{z}\,X^0$ and independent standard noise $g$, the candidate log likelihood relative to noise contributes
\[
              z X^0\cdot X^1+\sqrt z\,g\cdot X^1-z\|X^1\|^2/2.
\]
Take the log integral over the candidate prior and differentiate the expectation, integrating the noise by parts. Exchangeability gives half the expected squared norm of the posterior mean before normalization by $n$. All norms here are bounded for fixed $n$. The identities extend to zero from the right by continuity. In particular the derivatives are nonnegative and nondecreasing in every strength by degradation and conditional projection.

At zero matrix strength, uniformly on compact parameter sets,
\[
                    D_n(0,a,b)\to\phi(a)+u^2\psi(b).
\]
For the binary variables this is exact and $\phi'=\mathcal D/2$. For the sphere the observation norm divided by $\sqrt d$ tends to $\sqrt{1+b}$. Integrating over its angle with the candidate gives the limiting log likelihood per coordinate
\[
    -b/2+\max_{|z|<1}\{\sqrt{b(1+b)}\,z+\tfrac12\log(1-z^2)\}
                         =\psi(b)
\]
by the sphere density and the elementary Laplace bound. The log likelihood is bounded after division by $d$ by a constant times one plus the normalized observation norm. Thus expectations converge, and the derivative bounds give uniformity.

\lead{Concentration along an ordered family.}
At any fixed matrix strength, allow both side strengths to depend nondecreasingly on a parameter $s$ in a bounded interval, with the second increasing by at least the change in $s$ and bounded below by a positive constant. All strengths are in a fixed compact set. Then
\begin{equation}\label{eq:mixconc}
           \int \E\langle(R_V-q_V)^2\rangle\,\dd s=o(1),
\end{equation}
uniformly over these deterministic choices including the bounded matrix strength. Here are details. Write $P$ for the random log likelihood divided by $d$ and $g$ for the noise in the second side channel. Put
\[
        L=R_V-\tfrac12+\frac{g\cdot V^1}{2d\sqrt b}.
\]
Then $P_b=\langle L\rangle$, and
\[
 P_{bb}=d\langle(L-\langle L\rangle)^2\rangle
                    -\frac{\langle g\cdot V^1\rangle}{4d b^{3/2}}.
\]
On integrating expectations in $s$, $\E P_{bb}$ has bounded integral, by monotonicity in both strengths of $\E P_b=q_V/2$ and the lower bound on the increase in $b$. For instance bound forward differences in $b$ by the corresponding forward differences along the path and apply Fatou on interior intervals. Thus the integrated posterior variance of $L$ is $O(1/d)$.

For the fluctuations of $\langle L\rangle$, $P-\|g\|\sqrt b/\sqrt d$ is convex in $b$ by the same identity. Both this expression and $P$ have variance $O(1/d)$ by Gaussian concentration conditionally on the truth, uniformly on compact sets. Indeed the total squared noise gradient of the normalized log likelihood is $O(1/d)$ by the signal norms. The conditional means are constant by rotations and row sign changes. Bound the derivative of the convex expression by differences with step $\delta$ on either side, holding the other strengths fixed. The fluctuation of each difference has mean absolute size $O(1/(\delta\sqrt d))$. The integrated spread of the expected slopes is $O(\delta)$ by the same monotone path comparison applied to $q_V$, and smoothness of the correction on the chosen positive interval. Endpoint strips of width $\delta$ cost $O(\delta)$ by the derivative bounds in expectation. Taking $d\to\infty$ then $\delta\to0$ proves integrated mean absolute concentration. The derivatives have bounded fourth moments by $|R_V|\le1$ and Gaussian norm bounds, so this implies integrated mean square concentration.

Finally $\E\langle L\rangle=q_V/2$ and, by integration by parts,
\[
   \E\langle L R_V\rangle=\E\langle R_V^2\rangle
             -\tfrac12\E\langle R_V (V^1\cdot V^2/d)\rangle
                      \ge \tfrac12\E\langle R_V^2\rangle .
\]
The inequality is exchangeability and Cauchy--Schwarz. Thus the variance of $R_V$ is at most four times that of $L$ including both sources of randomness, proving~\eqref{eq:mixconc}.

\lead{Interpolation.}
Fix $a,b$, choose $s\in[\delta,2\delta]$ and start the auxiliary strengths at $a,b+s$. Run time $l$ from zero to one, matrix strength $\theta(1-l)$, and auxiliary strengths $A_l,B_l$ with
\[
       A_l'=\theta q_V,\qquad B_l'=\lambda(q_V),\qquad
       \lambda(q)=\min(K,(q/(1-q)-b)_+).
\]
Use a fixed $K>\theta/u^2$, and evaluate $q_V$ at the current three strengths. These deterministic equations give an ordered flow as a function of $s$. The strengths are increasing in the weak sense and $B_l$ increases by at least the initial change. Indeed the velocities are nondecreasing in both coordinates. Existence, uniqueness and comparison follow from local Lipschitz continuity, for fixed dimension, by differentiation of the bounded prior averages away from zero. At zero one may take Gaussian integration by parts to cancel each $1/\sqrt z$ in a first derivative, giving locally bounded derivatives also there. The velocity bound keeps all paths in a common compact set.

By~\eqref{eq:mixtangent} the derivative along the path is
\[
       \frac{u_n^2}2\lambda(q_V)q_V
                -\frac\theta2\,\E\langle R_\eta(R_V-q_V)\rangle.
\]
Integrate and average over $s$. The last term vanishes in the limit by~\eqref{eq:mixconc}. By the endpoint formula, Lipschitz continuity and convexity of $\phi,\psi$, Jensen's inequality bounds the initial value at $a,b$ by the maximum over $0\le q\le1$ of
\[
           \phi(a+\theta q)+u^2\psi(b+\lambda(q))
                         -u^2\lambda(q)q/2
\]
up to $O(\delta)+o(1)$. For $q$ with no clipping this is the objective of~\eqref{eq:KLupper}. Below $q=b/(1+b)$ it is nondecreasing. Above the upper clipping point its derivative is at most $(\theta-u^2 K)/2<0$. Sending $\delta$ to zero proves the upper bound.

For $a=b=0$ the derivative in $q$ of the objective in~\eqref{eq:KLupper} is
$\frac12(\theta\mathcal D(\theta q)-u^2 q/(1-q))$, giving the unique maximum at $p$. As a function of $\theta$ the maximum has derivative $p\mathcal D(\theta p)/2$ by continuity and uniqueness. The algorithm~\eqref{eq:baystat} at each positive supercritical strength yields
\[
             \liminf_n 2\partial_t D_n(t,0,0)
                                  \ge p(t)\mathcal D(t p(t)).
\]
Indeed the left side before the limit is the expected squared norm of the posterior mean of $\eta V^\top$, divided by $nd$. Test this projection against $\sqrt d\,\widehat\eta e^\top$, which does not require the true orientation. Its normalized expected inner product with the truth tends to $\sqrt p\,a$, and its normalized expected squared norm tends to $a$ in~\eqref{eq:ampbay}. Cauchy--Schwarz gives the bound, trivial also below threshold. Integrating by Fatou from zero strength proves equality at zero side information.

\subsection{Predicting a data-dependent pair of tests}

We record a consequence stronger than the bounds in Theorem~\ref{th:mixloss}. At $\theta>u$ take $e,\widehat\eta$ from~\eqref{eq:baystat}, oriented in analysis as there. For any choice using the data and independent randomness, $\|q\|\le1$ and $\|z\|\le\sqrt n$,
\begin{equation}\label{eq:allsignals}
     v_*^\top q=\sqrt p\,e^\top q+o_p(1),\qquad
              \eta^\top z/n=\widehat\eta^\top z/n+o_p(1).
\end{equation}
Below and at the threshold both left sides vanish in probability. This statement applies to each procedure under the prior. It is not a simultaneous claim over procedures allowed to use the latent variables.

Indeed give the estimator both extra Gaussian channels at small fixed strength $s>0$. Denote the posterior means of $v_*,\eta$ by $\bar v,\bar\eta$. By convexity in each auxiliary strength,~\eqref{eq:KLupper} and equality at zero, the upper limits as the dimension grows and then $s\downarrow0$ satisfy
\[
  \limsup_{s\downarrow0}\limsup_n\E\|\bar v\|^2\le p,\qquad
  \limsup_{s\downarrow0}\limsup_n\E\|\bar\eta\|^2/n\le \mathcal D(\theta p).
\]
For example use a forward difference with step $\sqrt s$ for either partial derivative, bounding the subtracted value below by $D_n(\theta,0,0)$. The upper objective has derivatives at zero given by its unique maximizing $p$, with the opposite auxiliary increment of order $s$. Apply~\eqref{eq:mixtangent}.

At $p>0$ the side channel for $V$ orients $e$ correctly with probability tending to one, by~\eqref{eq:baystat} and a scalar Gaussian tail. Call this version $e_s$ and orient the row estimate accordingly. The tower property and~\eqref{eq:baystat} therefore show that
\[
   \E\|\bar v-\sqrt p\,e_s\|^2+
             \E\|\bar\eta-H(\mat e_s)\|^2/n
\]
vanishes in the same successive limits. On any $q,z$ selected without the extra observations, the posterior predictions of the two left sides of~\eqref{eq:allsignals} have respective mean square errors at most $1/(sd)$ and $1/(sn)$, simply by using the corresponding noisy scalar observations on these choices. This proves~\eqref{eq:allsignals}, including the zero case by the bounds on the posterior norms. Apply Cauchy--Schwarz on the right and maximize over binary assignments on the left space, using $\E|f(Y)|=2\Phi(m)-1$. This proves Theorem~\ref{th:mixloss}.\fin
\section{Replacing the hidden mixture after prediction}\label{sec:replacement}

The inference formula alone concerns estimating the unknown vectors. There is a further consequence for the entire matrix. One can remove the hidden variables from the search problem, at the cost of keeping one observed column, one linear restriction on the remaining columns and two simple rules for translating empirical information into predictions. This allows arbitrary subsequent optimization, including exhaustive search, at the scale of empirical projection distributions.

Use the uniform prior on $v_*$. Suppose first that $\theta>u$ and take $p,m,Y,f,a,\beta,H$ as in~\eqref{eq:ampbay} and~\eqref{eq:baystat}. Write
\[
                 \zeta=Y+\beta f(Y),\qquad \nu=\Law(\zeta).
\]
Independently draw $e_0$ uniform on the unit sphere, $z$ with iid coordinates of law $\nu$, and $Z$ an $n$ by $d$ matrix of independent standard normals. Define
\begin{equation}\label{eq:onecomponent}
      \mat_0=z e_0^\top+P_{H(z)}^\perp Z P_{e_0}^\perp,
               \qquad P_w^\perp=I-ww^\top/\|w\|^2 .
\end{equation}
Notice that $\mat_0 e_0=z$ and $\mat_0^\top H(z)$ is exactly parallel to $e_0$.

\begin{theorem}[A Gaussian replacement after fitting]\label{th:mixreplace}
For the observable direction $e$ in~\eqref{eq:baystat} before orienting by the truth, choose a version equivariant in law under row permutations and right rotations. For instance randomly permute the rows before making the sample split and use a random initial orientation. There are couplings of the two experiments with
\[
              \|\mat-\mat_0\|_F/\sqrt n+\|e-e_0\|\ \longrightarrow\ 0
                             \qquad\text{in probability}.
\]
The assertion holds for any equivariant version satisfying the empirical marginal law and stationarity conclusions in~\eqref{eq:baystat}. For $\theta\le u$ one can couple $\mat$ directly to $Z$ with $\|\mat-Z\|_F/\sqrt n\to0$ in probability, with no fitted direction included.
\end{theorem}

The Frobenius scale here is the size of the signal itself. Small error on this scale gives simultaneous small empirical root mean square errors for all unit directions in the coupling. The theorem concerns joint laws. It does not assert that the residual is independent Gaussian conditionally on a specified realization of the fitted vectors, nor that an arbitrary discontinuous algorithm produces the same answer on both matrices.

Recall that after conditioning on an entire AMP transcript, the remaining block off the query spans is independent Gaussian \citep{bayatimp}. See also \citet{celentano} for Gaussian comparison after AMP. Passing from that transcript to just one fitted axis is a separate issue. We use an approximate stationarity argument in the spirit of conditioning on a planted TAP point \citep{huang,hmp}. The two-sided projected Gaussian law and determinant calculation have close antecedents in Kac--Rice bounds for empirical risk \citep{maillard,asgari}. Here the volume cost of finding a direction with the observed profile cancels the likelihood of the planted mixture.

We give the proof in three steps. First we compute the typical determinant for an approximate critical point. Then we bound the spherical volume for which it remains approximately critical. Finally the resulting exponential cost cancels the likelihood of the mixture, leaving the extra cost of any deviation in the residual Gaussian matrix.

\subsection{A determinant at a stable solution}\label{sec:mixdet}

Let
\[
  T=H'(\zeta)=\frac{f'(Y)}{1+\beta f'(Y)},\qquad
  t_0=\frac{m}{1+\beta m},\qquad
  \lambda=\E[\zeta H(\zeta)]=m+\beta a=D+\E f'(Y).
\]
Indeed $\E Y f(Y)=m$, $\E f'(Y)=m(1-a)$ and $D=ma+\beta a$. Define
\[
            L(y)=u^2/y+\E\frac{T}{1-yT}\qquad(0<y<1/t_0).
\]
Then $0\le T\le t_0$, $L(\beta)=\lambda$ and $L'(\beta)<0$ by the strict bound on the derivative of the prediction recursion in Section~\ref{sec:mixbayes}. Fix some $\beta'>\beta$ with $\beta'<1/t_0$ and $L(\beta')<\lambda$.

Let $T_n$ be any deterministic diagonal with entries in $[0,t_0]$ whose empirical laws converge to that of $T$, and let $G$ be an $n$ by $(d-1)$ standard normal matrix. For a real symmetric matrix $A$ write
\[
      \mathcal J_c(A)=n^{-1}\sum_i\log\max(c,|\lambda_i(A)|).
\]
Use a fixed $0<c<(\lambda-L(\beta'))/4$. We claim
\begin{equation}\label{eq:mixdet}
 \mathcal J_c(\lambda I-G^\top T_n G/n)
          \ \longrightarrow\
       \mathcal J=u^2\log(u^2/\beta)
                    +\E\log(1-\beta T)+\beta\E\frac{T}{1-\beta T}
\end{equation}
in probability, with failure probabilities $\exp(-\Omega(n^2))$ at each fixed tolerance for all large $n$.

\lead{The spectral edge needed for the calculation.}
Put $B=G^\top T_n G/n$. Its largest eigenvalue is at most $L(\beta')+o_p(1)$. Write it as the supremum over $\|q\|=1$ and all $v\in\R^n$ of
\[
             2v^\top T_n^{1/2}Gq/\sqrt n-\|v\|^2 .
\]
By Gaussian comparison the expectation is bounded above by the same expected supremum replacing $v^\top T_n^{1/2}Gq$ by
$v^\top T_n^{1/2}g+\|T_n^{1/2}v\|\,h^\top q$ with two independent standard normal vectors. Indeed the increment variances only increase by Cauchy--Schwarz, so one may apply the Gaussian supremum comparison with common offsets, first on compact sets. Bound the last term after scaling by
$\beta'\|T_n^{1/2}v\|^2+\|h\|^2/(n\beta')$.
Optimizing in $v$ gives the bound
\[
         (d-1)/(n\beta')+n^{-1}\tr T_n(I-\beta'T_n)^{-1}.
\]
Gaussian concentration for the square root of the top eigenvalue now gives the asserted edge bound.

\lead{Trace and integration.}
For $l\ge\lambda$ put $y_n(l)=n^{-1}\tr(lI-B)^{-1}$ on the high-probability edge event. Uniformly on compact subintervals of this half-line it converges in probability to the smaller-branch solution $y(l)$ of $L(y)=l$, with $0<y(l)\le\beta$. Here are details. Write $g_i^\top$ for row $i$ of $G$, $t_i$ for the corresponding diagonal entry, $B_i=B-t_i g_i g_i^\top/n$ and $h_i=g_i^\top(lI-B_i)^{-1}g_i/n$. Uniformly over $i$ and such $l$,
\[
    h_i=y_n(l)+o_p(1),\qquad
    l y_n(l)-(d-1)/n=n^{-1}\sum_i \frac{t_i h_i}{1-t_i h_i}.
\]
The first claim uses independence of the deleted row and $B_i$, concentration of bounded Gaussian quadratic forms and rank-one interlacing. Impose the edge bound on $B_i$ before conditioning, and use a mesh with the common resolvent and row norm bounds to obtain uniformity. The identity follows from the rank-one inverse formula. The denominators stay bounded below since $1/(1-t_i h_i)=1+t_i g_i^\top(lI-B)^{-1}g_i/n$. At large fixed $l$, $y_n(l)$ is small by the edge bound. The displayed identities prevent a crossing of $\beta$ in the limit for $l>\lambda$, or of any fixed point slightly larger than $\beta$ with $L$ strictly smaller than $\lambda$ throughout $l\ge\lambda$. More precisely apply the identities at a possible first crossing from large $l$, where the right side has a deterministic limit because the proposed crossing point is below $1/t_0$. Strict decrease of $L$ up to $\beta$ by convexity then identifies every subsequential limit.

On the edge event the derivative of the normalized log determinant at $l$ is $y_n(l)$, and at large $l$ its difference from $(d-1)\log(l)/n$ is uniformly $O(1/l)$. The function
\[
      u^2\log(u^2/y(l))+\E\log(1-y(l)T)+l y(l)-u^2
\]
has derivative $y(l)$ and the same limiting normalization at infinity. Integrating gives~\eqref{eq:mixdet}, since clipping is inactive on the edge event. Finally the function $x\mapsto\log\max(c,|\lambda-x^2|)$ is globally Lipschitz. By the singular value perturbation inequality in Frobenius norm the clipped average is $O(1/n)$-Lipschitz in $G$. Concentration about its median gives the claimed probability.

\lead{A simultaneous version.}
For a unit vector $q$ and a matrix $X$ let $z_q=Xq$, and use an orthonormal basis $Q$ of $q^\perp$. Put
\[
  g_q=Q^\top X^\top H(z_q)/n,\qquad
  \lambda_q=z_q^\top H(z_q)/n,\qquad
  B_q=Q^\top X^\top\diag(H'(z_q))X Q/n .
\]
For every $\epsilon>0$ there is $\delta>0$ such that, on a typical sample from the mixture,
\begin{equation}\label{eq:unidet}
   W_2(\Law_n(z_q),\nu)<\delta\quad\Longrightarrow\quad
         \mathcal J_c(\lambda_q I-B_q)\le\mathcal J+\epsilon
                       \quad\text{for all unit }q .
\end{equation}
We use the same $c$ as above.

Indeed take the null law first. For each fixed $q$ condition on $z_q$. The other columns in these coordinates are independent standard normal. Closeness of the mark law ensures closeness of $\lambda_q$ and weak closeness of the empirical derivative law. The concentration bound just proved holds uniformly in a sufficiently small fixed neighborhood, by the subsequence criterion for convergence of the medians and the common Lipschitz bound. On $\|X\|_{\op}\le K\sqrt n$ for any fixed $K$ one can extend from a fixed fine net. The changes in the mark law and $\lambda_q$ are Lipschitz in $q$. Rotate the frames by a rotation of operator distance $O(\|q-q'\|)$ from identity. Then the change in $B_q$ has Frobenius norm $O_K(\sqrt n\|q-q'\|)$, by the bounded Lipschitz derivative of $H$ and the operator norm bound. This suffices by the eigenvalue perturbation inequality. The net costs only $\exp(O(n))$. The remaining superexponential bound on failure with this operator cutoff transfers to the mixture by Cauchy--Schwarz, since each fixed signal shift has squared Frobenius norm $n\theta$ and its Gaussian likelihood ratio has second moment $e^{n\theta}$. Take $K$ large enough for the operator event to have probability tending to one.

\subsection{Volume near an approximate stationary point}\label{sec:mixvol}

Use a small radius $r>0$, independent of dimension, and suppose $\|X\|_{\op}\le K\sqrt n$. Assume $\|g_q\|\le r^2$ and $\mathcal J_c(\lambda_q I-B_q)\le\mathcal J+\epsilon$. A spherical set of directions $q'$ at distance $O_{K,c}(r)$ from $q$ satisfies
\begin{equation}\label{eq:mixgrad}
        \|g_{q'}\|\le r+C_{K,c}r^2
\end{equation}
and has uniform sphere probability at least
\begin{equation}\label{eq:mixvolume}
            \exp\{n[(d-1)\log(r)/n-\mathcal J-\epsilon-o_n(1)]\}.
\end{equation}
In volume calculations a fixed factor such as $1/2$ contributes only to $o_n(1)$.

To see this work in the graph chart
\[
         q(w)=q\sqrt{1-\|w\|^2}+Qw .
\]
For the symmetric matrix $B_q-\lambda_q I$ replace the absolute values of its eigenvalues by their maxima with $c$, giving a positive definite matrix $D_q$. Take $w$ uniform on $D_q^{-1}$ times the ball of radius $r$ in $\R^{d-1}$. For $r<c/2$ this is within the chart. To first order the tangent gradient in the coordinates of $Q$ changes by $(B_q-\lambda_q I)w$, of norm at most $r$. For detail expand
\[
 F(v)=(I-vv^\top)X^\top H(Xv)/n
\]
at $v=q$. The omitted normal component of the first derivative along $Qw$ has norm at most $\|g_q\|\|w\|$. The difference of $q(w)$ from $q+Qw$ costs $O_K(\|w\|^2)$ by boundedness of $H,H'$ and the operator bound. In the resulting expansion the only error requiring more than this bound comes from Taylor expanding $H$ entrywise. By boundedness of $H''$ it is at most
\[
                     C_K\left(n^{-1}\sum_i |(XQw)_i|^4\right)^{1/2}.
\]
The expectation of the average fourth power is $O_{K,c}(r^4)$ by the fourth moments of a uniform ball and the row norm bound $K\sqrt n$, since $d/n$ stays positive. Thus at least half the ellipsoid achieves~\eqref{eq:mixgrad}. The chart area factor is at least one, and the ratio of the volume of the unit $(d-1)$-ball to the sphere area has log $O(\log d)$. The volume determinant gives~\eqref{eq:mixvolume}.
\subsection{Transferring concentration to the mixture}\label{sec:mixtransfer}

Give pairs $(X,q)$ the distance
\[
             \min\{1,\|X-X'\|_F/\sqrt n+\|q-q'\|\}.
\]
By Kantorovich duality it suffices to show convergence of expectations between the two laws for \emph{any sequence} of $1$-Lipschitz tests $T_n$ with values in $[0,1]$. Average each test over row permutations and simultaneous right rotations. Both laws are invariant, and the averaged tests have the same Lipschitz bound. Thus take invariant tests. Write $b_n$ for the mean on~\eqref{eq:onecomponent} and fix $\alpha>0$.

\lead{Three costs at a fixed direction.}
Under the null law of $X$, hold $q$ fixed and require
\[
        W_2(\Law_n(z_q),\nu)\le\delta,\quad
        \|g_q\|\le r+C_{K,c}r^2,\quad
                  |T_n(X,q)-b_n|>\alpha .
\]
First, the probability of the mark condition is at most $\exp[-n(I-\epsilon)]$ for all sufficiently small $\delta$ and large $n$, where
\begin{equation}\label{eq:markentropy}
     I=\KL(\nu\|\N(0,1))
       =\phi(m^2)+\beta m+\tfrac12\beta^2 a
                                      -\E\log(1+\beta f'(Y)).
\end{equation}
Indeed compute the density by the increasing change of variable $y\mapsto y+\beta f(y)$ from the two-normal mixture. The input log density relative to standard normal is $\log\cosh(my)-m^2/2$. The mean change in half the square is $\beta m+\beta^2a/2$. The log density ratio of the output is continuous with at most linear growth, so its empirical mean is at least $I-\epsilon$ on the mark event. This proves the bound by change of measure.

Conditionally on the marks, $g_q$ is centered Gaussian of covariance $\|H(z_q)\|^2 I/n^2$. Bounding its density by its value at zero and using the Euclidean ball volume gives conditional probability of the second event at most
\[
   \exp\left\{n\left[\frac{d-1}n\log r
                  +u^2\left(\frac12-\log(u\sqrt a)\right)+\epsilon\right]\right\}
\]
for small $\delta,r$ and large $n$, since $\|H(z_q)\|^2/n$ is close to $a>0$.

For the third cost, after conditioning on the first column and the gradient, the remaining block off $q$ and $H(z_q)$ is fresh standard Gaussian. The conditional matrix has the form~\eqref{eq:onecomponent} at those fixed inputs plus the term $nH(z_q) g_q^\top Q^\top/\|H(z_q)\|^2$. This term changes the test by $O(r)$ at most. With it removed, the conditional mean differs from $b_n$ by at most $C\delta+o(1)$ uniformly on the mark event. In fact draw independent marks from $\nu$, match their order statistics with the specified marks, and rotate the right direction to $q$. These operations preserve the expectation of the invariant test by Gaussian invariance. Conditional on both mark lists use the same independent residual Gaussian matrix. The root mean square discrepancy of the columns has mean at most $\delta+o(1)$ by convergence of iid empirical laws in $W_2$ and uniform integrability. The unit vectors along the transformed marks differ by at most a constant times this discrepancy by the lower norm bound on the specified list. The change of the left projection has rank at most two, so the expected normalized Frobenius error from changing it in the Gaussian block satisfies the same bound. It follows from conditional Gaussian concentration that, for sufficiently small $\delta,r$ and all large $n$, the conditional probability of the third event is at most $e^{-c_\alpha n}$, with $c_\alpha>0$ independent of $\epsilon,\delta,r$.

\lead{A cancellation.}
Set
\[
    \mathcal I=\phi(\theta p)+\tfrac12 u^2(p+\log(1-p)).
\]
Under the mixture the log likelihood ratio relative to the null divided by $n$ tends to $\mathcal I$ in probability. Its expectation was computed in Section~\ref{sec:mixKL}, and its variance vanishes by the same conditional concentration used in~\eqref{eq:mixconc}. On the other hand, the three costs and the spherical volume give the identity
\begin{equation}\label{eq:preplanted}
        -I+u^2\left(\tfrac12-\log(u\sqrt a)\right)
                                      +\mathcal J=-\mathcal I.
\end{equation}
Indeed $1-\beta T=1/(1+\beta f'(Y))$ and the logarithms from the change of variables and determinant cancel. Use $\beta^2 a=u^2(1-p)$, $\beta m a=u^2p$ and $\E f'(Y)=m(1-a)$ in the remaining terms.

Consider matrices with operator norm bounded by $K\sqrt n$ having some direction $q$ with mark law within $\delta/2$ of $\nu$, gradient of norm at most $r^2$, determinant bound~\eqref{eq:unidet} and test deviation above $2\alpha$. For small fixed $r$ the directions in~\eqref{eq:mixvolume} all pass the three tests just analyzed. Indeed take $r$ small after choosing $\delta$, using the operator bound to control the mark change. Integrating the fixed-direction probability and dividing by the lower volume gives null probability at most
\[
                   \exp\{n[-\mathcal I-c_\alpha+3\epsilon+o_n(1)]\}
\]
by~\eqref{eq:preplanted}. Choose $\epsilon<c_\alpha/5$, then $\delta,r$ as specified. On the event of log likelihood at most $n(\mathcal I+\epsilon)$ the probability under the mixture tends to zero. By~\eqref{eq:baystat} and~\eqref{eq:unidet}, the actual fitted direction meets the mark, gradient and determinant requirements with high probability, regardless of sign by symmetry of $\nu$ and oddness of $H$. The operator cutoff can be taken with probability tending to one. Thus its test value differs from $b_n$ by at most $2\alpha$ with probability tending to one. As $\alpha$ was arbitrary this proves the desired convergence uniformly over the tests.

For $p=0$ the normalized log likelihood tends to zero under the mixture. The same conclusion for the matrices alone follows directly by exponential concentration of the Lipschitz tests under the null and the likelihood bound. This completes the proof of Theorem~\ref{th:mixreplace}.\fin
\section{Recovering the observable regions}\label{sec:hiddenregion}

\lead{Proof of Theorem~\ref{th:hidreg}.}
First omit the labels and population overlap. Under the coupling of Theorem~\ref{th:mixreplace} the observable summaries change uniformly by $o_p(1)$ in Euclidean and $W_2$ distances for the same frame $Q$. Here one uses the bounded normalized operator norm also for the mark. In the replacement model use coordinates starting at $e_0$. For $Q^\top e_0=l$ its remaining block equals an orthonormal frame times $(I-ll^\top)^{1/2}$, by completing a partial isometry arbitrarily. Before taking the left projection, the corresponding scores of this frame are the projections of an independent $n$ by $(d-1)$ standard Gaussian matrix with the observed marks. Thus their weak limits pass exactly the specified marked tests, and every law passing those tests is approachable in $W_2$, by \citet[Theorem~7 and the trimming lemma]{full}. The mark has finite fourth moment. The left projection gives the empirical counterpart of~\eqref{eq:hidreg}. Its coefficient converges along weakly converging subsequences by boundedness and continuity of $H$, uniform second moment bounds and $\E H^2=a>0$. The same reasoning gives weak compactness of the summary set and continuity under quadratic transport for the attainment assertion. The case below threshold uses the unmarked form of that theorem directly.

The existence of a frame close to a given observable target transfers under the coupling. Minimize the distance to that target up to $1/n$ over a countable dense family of frames on the actual data with the estimated mark. This requires no knowledge of the auxiliary matrix in the coupling. Apply a random right rotation to the entire procedure first and undo it afterwards to ensure joint equivariance, including the reference. For $\theta>u$,~\eqref{eq:allsignals} now identifies the population overlap and all integrals involving the oriented true sign. Indeed take $z_i$ in that identity equal to any bounded continuous function of the observed mark and projected row, scaled to absolute value at most one. The orientation of the estimated pair used in that identity can instead be applied to the true pair. Since a function on binary labels is affine in the label, a countable convergence-determining family of such tests suffices. The same argument applies at $p=0$. Quadratic transport attainment follows from weak convergence and convergence of second moments, since the added sign has square one. This proves the theorem.\fin

For instance for each data-based direction $q$ above the threshold the scalar $l=e^\top q$ determines the asymptotic squared population overlap $p l^2$, hence the improvement $a(\theta p l^2)^2$ available from fitting two centers in the population subject to that direction. Here $a(\cdot)$ is the Gaussian absolute moment function of Section~\ref{sec:twopop}. To maximize the mean absolute training score at that population overlap take the supremum of $\E|T|$ in~\eqref{eq:hidreg} for the indicated $l$, with either orientation. The supremum is attained by compactness and the second moment bound. The same rule applies to the mean sign agreement of a fixed continuous soft classifier of one or several empirical projections. Thus a single calculation supplies tradeoffs for training and population information even for objectives other than the one used in~\eqref{eq:baystat}. The attainment here is by unrestricted search.
\subsection{What can be achieved with few linear observations?}\label{sec:hidread}

We can impose a measurement restriction on the entire experiment of Section~\ref{sec:hiddenregion}. One subtlety is essential. A small perturbation of the matrix in Frobenius norm need not preserve the results of an adaptive sensing algorithm. Each observation is an exact real number and subsequent requests can be discontinuous in it. We therefore use the volume argument in the replacement theorem again.

\lead{The marked Gaussian construction.}
For independent Gaussian rows and deterministic marks converging in $W_2$, the arguments in \citet[Sections~2--4]{restricted} retain an initial mark. Here are the details needed to pass from finite experiments to the limit. Both the mark and the independent seed may enter the approximating bounded Lipschitz functions in the predictable decomposition. Conditional centering over a new increment still preserves the mark. The empirical averages used to normalize the fixed finite list converge by the conditional law of large numbers with these marks. Approximate the functions at the limiting mark law first. The perturbation at any fixed accuracy is controlled by Lipschitz continuity and the convergence of the marks. The alternating products and the finite Gram bounds of that proof are unchanged. Use independent uniform right directions in fresh spaces, which preserves right equivariance. Thus the construction attains the stated $W_2$ closure at fixed accuracy. It is robust to errors $o_p(\sqrt n)$ in operator norm and in the Euclidean norm of the mark list by induction through its fixed number of products and normalizations.

For clarity this closure is also weakly compact. It suffices by diagonal approximation to consider finite experiments. In a weakly converging sequence of finite experiments split any increments of trace larger than $\epsilon$ using independent Gaussian pieces, keeping the old predictor until the last piece. Group successive pieces greedily into blocks with trace at most $2\epsilon$ (take $\epsilon<1$). There are at most $1+r/\epsilon$ blocks. A predictor from before a block satisfies the bound at its end up to $2\epsilon I$. Pass to a subsequence with fixed block count, convergent covariances and joint weak convergence of marks, block increments, displacement and the predictors, by bounded second moments. The next increment is still independent of all earlier information, including the predictor just before it. Second moment inequalities pass by lower semicontinuity in every direction. Simulate predictors and displacement successively by their conditional laws using initial seed randomness. This can only improve prediction. Divide increments and displacement by $\sqrt{1+2\epsilon}$ and append an independent increment of covariance $2\epsilon I/(1+2\epsilon)$ to repair all budgets. The cost is $O(\sqrt\epsilon)$ in $W_2$ and the initial mark is preserved. Letting $\epsilon$ decrease proves weak closedness. The second moment bound gives tightness.

For each fixed positive weak distance from this compact set, the violation probability for a sensing output on such Gaussian data is $\exp(-\Omega(n))$, uniformly for marks sufficiently close to $\nu$ in $W_2$ and a sufficiently small fixed fraction of measurements. To check this extend the proof of \citet[Section~4]{restricted}. Include the deterministic mark in each bounded Lipschitz test of a fresh Gaussian increment against the earlier variables. The same conditional Hoeffding bound holds since the test can vary with the row. Nothing changes in the coefficient and cut nets, and the limit has the required mark law independent of the fresh increments conditionally on the earlier variables. The argument bounds displacement second moments and every prediction error as before. For weak distance no replacement of escaped moments is needed. Finally the Gaussian simulation of scalar measurements at the end of that proof retains the same mark list on both inputs, so the error in joint law is bounded by the same output transport estimate. If no uniform tolerances and positive rate worked, a diagonal choice of marks with error tending to zero, fractions tending to zero and events of probability $\exp(-o(n))$ would contradict this argument.

\lead{Conditioning a discontinuous algorithm.}
Consider first the two observable coordinates consisting of the estimated overlap and the empirical law without labels. Use a bounded Lipschitz distance for laws. Conditional on any fixed direction $q$ and fixed values of $z_q,g_q$ under the null in Section~\ref{sec:mixtransfer}, the observation matrix is a deterministic affine function of an independent $n$ by $(d-1)$ standard Gaussian matrix, projected on the left off $H(z_q)$. For an affine input $A+PGR^\top$, a test matrix $M$ requires only the scalar test $P^\top M R$ of $G$ plus a known offset. Thus each scalar observation, including an adaptively chosen one, costs at most one scalar linear observation of that Gaussian matrix. In bounding what the processor can do we may supply all the deterministic values in the conditioning.

For a returned frame $Q$ write $l=Q^\top q$ and complete its remaining block as in Theorem~\ref{th:hidreg}. The resulting residual frame uses no further data. By the preceding Gaussian bound, for every fixed tolerance the observable pair
\[
              (Q^\top q,\Law_n(z_q,XQ))
\]
is within tolerance of the second set with its latent coordinates omitted, except with probability $e^{-c n}$ conditionally on the mark and gradient tests there. Use sufficiently small fixed mark and gradient tolerances. To see the uniformity of this last transfer, also impose a fixed large normalized operator bound on the independent matrix, with exponential failure probability. This bounds empirical second moments. Along every limit of successful residual laws and overlaps the empirical left projection has the coefficient in~\eqref{eq:hidreg} by uniform integrability of first moments. The deterministic extra gradient block has normalized Frobenius norm bounded by a constant times the gradient tolerance. A compactness contradiction as tolerances decrease proves the claim.

This exponential exception replaces the fixed-direction test in Section~\ref{sec:mixtransfer}. Crucially, for one input matrix and one choice of algorithm coins, keep the actual output $Q$ \emph{fixed} as the reference direction $q$ varies in the volume argument. The distance of the observable pair from the target set is uniformly Lipschitz in $q$ on the operator event. Indeed the estimated overlap changes by at most the change in $q$, the mark changes by at most $K$ times this in empirical root mean square, and the other scores do not change at all. The integration over $q$ and the cancellation~\eqref{eq:preplanted} therefore apply without a continuity requirement on the algorithm. The unobservable coordinates follow in probability by~\eqref{eq:allsignals} exactly as before. For $\theta\le u$ use the exponential unmarked Gaussian sensing bound directly with the zero likelihood rate. This proves the converse including the fixed-fraction statement.

\lead{Producing a desired residual law.}
Take $\theta>u$. Given the estimated $e$ and $z_e=\mat e$, write $b=H(z_e)/\|H(z_e)\|$ and use fresh independent standard Gaussian vectors $g_d,g_n$. Simulate products by
\[
           W=P_b^\perp\mat P_e^\perp+b g_d^\top+(P_b^\perp g_n)e^\top .
\]
In the replacement experiment this completion is an iid Gaussian matrix $W_0$ independent of $e_0,z$. Couple the two versions with common fresh coins. Then
\[
      \|W-W_0\|_{\op}=o_p(\sqrt n),\qquad
                         \|z_e-z\|=o_p(\sqrt n)
\]
by Theorem~\ref{th:mixreplace}, the mark norm bound and bounded Lipschitz $H$. Run the fixed-accuracy marked projection construction on $W,z_e$. Its frame differs by $o_p(1)$ from the ideal one by the same robustness argument as in Section~\ref{sec:mixtureamp}, by the fixed number of normalized continuous steps with nonsingular limiting Grams. In the ideal model this frame is independent of $e_0$, so projection off $e$ and reorthogonalization change the result by $o_p(1)$. Combine the resulting residual frame with $e$ using the prescribed $l$ and $(I-ll^\top)^{1/2}$. Since $P_b^\perp W P_e^\perp=P_b^\perp\mat P_e^\perp$, it remains to bound the omitted left component. Exactly,
\[
 \frac{\|bb^\top\mat P_e^\perp\|_{\op}}{\sqrt n}
 =\frac{\|P_e^\perp\mat^\top H(z_e)/n\|}{\|H(z_e)\|/\sqrt n}=o_p(1)
\]
by~\eqref{eq:baystat}. This gives the desired output. For the nominally latent coordinates use Theorem~\ref{th:hidreg}'s argument. The unmarked case uses the same robustness and Theorem~\ref{th:mixreplace} with no completion.

For precision about the complexity claim, the auxiliary direction in Theorem~\ref{th:mixreplace} uses a slowly improving sequence of accuracies. Fix the desired law tolerance and its finite marked construction first. Replace $e$ in the implementation by a prediction direction of sufficiently high \emph{fixed} accuracy. Up to sign its distance from $e$ is then sufficiently small with probability tending to one. Indeed its squared population overlap can reach $p$ to any fixed tolerance with this probability, and~\eqref{eq:allsignals} gives the corresponding inner product with $e$. Fix the following common orientation convention in the statement. Run one additional equivariant predictor at fixed accuracy high enough for its direction to be within $1/10$ of $e$ up to sign with probability tending to one. Make the signs of $e$ and of each more accurate predictor agree with this reference by the inner product test. This convention is compatible with joint invariance, the approximation in~\eqref{eq:baystat} up to sign and the orientation of the true pair in the evaluation. Thus there is no ambiguity even in the signed observable coordinate. On the high-probability regularity events, the operator and mark errors caused by this replacement are bounded, in normalized units, by a constant times the direction error. All fixed subsequent operations are continuous with a common modulus there, including orthogonalization. Approximate the scalar function $H$ uniformly as well, if needed, after fixing the tolerance. Each use of the completed matrix takes one product with the actual matrix and linear additional work per column. This proves Theorem~\ref{th:hidread}.\fin
\section{Verification and disclosure}

The companion \href{https://github.com/joshnunley/gaussian-mixture-projections/tree/v1.0.0}{\texttt{gaussian-mixture-projections}} gives Lean checks of selected deterministic steps. These include the polynomial margins in Appendix~\ref{sec:hopfieldexternal}, the comparison of overlap formulas, prediction identities and the cancellation in~\eqref{eq:preplanted}. The guide states the hypotheses of each check. The stochastic analysis, projection theorems, state evolution, concentration and limiting arguments require the written proofs and cited inputs. No simulation or numerical optimization is used to certify a bound.

OpenAI models contributed to the mathematical development, drafting, literature checks, proof review and preparation of the Lean companion. Model review is separate from human checking.
\appendix
\section{A moving comparison with external field}\label{sec:hopfieldexternal}

The extra time interval before the fitting problem starts at one of two displaced points. We need a curvature bound on every constant piece of the equation, without an optimality hypothesis.

Suppose $X$ starts at a deterministic $h>0$, or at $\pm h$ with equal probabilities, at Brownian time zero. Allow any finite time horizon $T$, a terminal absolute value and any nonnegative nondecreasing integrable coefficient $\gamma$. Put
\[
   \Gamma(t)=\E v_x(t,X_t)^2,\qquad M(t)=\Gamma'(t)=\E v_{xx}(t,X_t)^2 .
\]
The values of these even moments are the same for either start.

\begin{lemma}[External field and a moving threshold]\label{lem:fieldcross}
On an open interval of constant coefficient $m>0$, at any interior time with
$\Gamma(t)<tM(t)$ and $M'(t)>0$, we have
\[
                        M(t)M''(t)>\tfrac32 M'(t)^2 .
\]
\end{lemma}

The recent proof of connected support for the SK model with external field \citep{lopattofield} is essential here. Its Theorem~2.3 gives positivity of the second derivative of $M$ under the corresponding nonpositive moment test when $M'=0$, in positive-temperature variables. We give the extension in detail since both the nonzero derivative and the subtraction of its square matter. We use the differential estimates, conditional density comparison and algebraic certificate from that work. A constant translation in two of its observables allows the certificate to apply with room for all errors of translation.

\subsection{The translated moments}

First use the equation with terminal $\log\cosh$ in the notation and units of \citet{lopattofield}. Its coefficient is an arbitrary cumulative distribution function in those units, constant at $m_0>0$ on the interval in question. Write $S=M(t)$ temporarily, since the letter $M$ will have the normalization of Section~6 of that paper. Use the conditions $\Gamma(t)<t S$ and $S'>0$, with primes here denoting time differentiation.

At the fixed time put $C=v_{xx}$, $C_0=C(t,0)$,
$\lambda^2=-C_{xx}(t,0)/(2C_0)>0$. In the following computation only, use $v$ as a spatial coordinate in units of $\lambda$ and $u$ as a function of this coordinate. All spatial derivatives of $C$ refer to the original argument $v/\lambda$. Define
\[
 u=-\frac{C_x}{2\lambda C},\quad
 \bar a=\frac{m_0 C}{\lambda^2},\quad
 \bar\mu=\bar a(0),\quad \bar j=u'-\bar a,\quad
       w=u^2,\quad X=\bar\mu-\bar a,\quad T=1-u'+2w .
\]
Use expectation under the law of $\lambda|X_t|$ weighted by $C^2/S$, denoted by $\rho$ in that work. From now on primes of spatial functions are derivatives in $v$. With $M=2\E w>0$ set
\begin{equation}\label{eq:translation}
 \epsilon=1-\E\bar a/M,\qquad
 a=\bar a+\epsilon M,\quad j=\bar j-\epsilon M,\quad
 \mu=\bar\mu+\epsilon M .
\end{equation}
In particular $X=\mu-a$ and $T=1-a-j+2w$ have not changed. This enforces the moment identity $\E a=2\E w=M$ used by the certificate. By \citet[(6.5)]{lopattofield}, with the original observables,
\[
 S'=2\lambda^2 S M\epsilon,\qquad
 S''=2\lambda^4 S\,\E\big[2(1-T)^2+3\bar a^2-24\bar a w\big] .
\]
Thus $0<\epsilon<1$. Use the definitions in (6.8) there, now for $a,j,\mu$. Explicitly
\[
 \xi=1/M=(1+g)/\mu,\quad g=\E X/M,\quad
 y=\E j/M,\quad k=(1-\mu)/\mu .
\]
Write $V_a,V_w,V_T$ for variances divided by $M^2$, $\chi=-\cov(a,w)/M^2$, $R_a=\E(aw)/M^2=1/2-\chi$ and $R_j=\E(jw)/M^2$. Direct expansion gives
\begin{equation}\label{eq:transgain}
 \frac{S''-\tfrac32(S')^2/S}{2\lambda^4 S M^2}
       = O+6\epsilon,\qquad
 O=2V_T+3V_a+24\chi+2y^2-9 .
\end{equation}
We retain the entire $6\epsilon$ to pay for changes to the inequalities going into $O$.

\lead{Inputs that survive the translation.}
The differential inequalities of \citet[Lemma~3.4 and (6.1)]{lopattofield} apply to the barred variables. In particular
\[
  0<\bar\mu\le1,\qquad \bar a'=-2u\bar a,\qquad
  1\ge u'\ge\bar a/\bar\mu,\qquad
        -2u\bar j\le\bar j'\le u\bar j
                 \qquad(v\ge0).
\]
Thus $w'\ge X'/\bar\mu$, $T'\ge 3(X'+w')/2$, and $w$ as a function of $X$ is convex, since $\bar j/\bar a$ is nondecreasing. As in (6.12)--(6.14) there, this gives
\begin{align}
  &0\le g\le\bar\mu/2,\quad
   0\le V_a\le 2g\chi\le\mu\chi,\qquad 0\le\chi\le\mu V_w,\notag\\
  & k-\epsilon/2\le y\le\xi-3g/2-3/4,\qquad
                      R_j\ge k R_a-\epsilon/(2\mu).
 \label{eq:transmeans}
\end{align}
For the bound $V_a\le2g\chi$ use the nonnegative covariance of $X$ and $w/X$ under the law weighted by $X$. The lower bounds follow from
\[
   j-ka=u'-a/\mu\ge-\frac{\epsilon M}{\mu}\frac{X}{\bar\mu}.
\]
For $y$ use $gM/\bar\mu\le M/2$ and $M/\mu\le1$. For $R_j$ use $X\le\bar\mu$.

Set $\kappa=169/625$. Use the density parameters $\theta,d,\Sigma$ and $H$ of \citet[(6.3), (6.4), (6.19), (6.21)]{lopattofield}. These are local variables, unrelated to any data dimension or spike strength. More precisely, $s=d+2\psi'(v^2)$ in that density representation and $V$ denotes its negative log-density. Use
\[
 \Sigma=2\E[sw]/M,\qquad H=\E[(uV'-u')^2]/M^2 .
\]
The denominator uses $M=2\E w$ throughout, even before translation of $\bar a$. The density is unchanged, so Lemma~4.1 and Proposition~5.3 there give
\[
  0\le\theta\le\kappa,\qquad
           \Sigma\ge d>\theta^2/\kappa .
\]

The standing identity (6.2) there would fail for $\bar a$. We give the corrections needed to use the estimates with $M=2\E w$. The proofs of (6.16)--(6.26) in that work, applied before translation and using $\E w=M/2$, give
\begin{align}
   y&\ge a_0+\epsilon/(4\xi)+\Sigma/2-\theta\xi/(d+4-\mu),
          &a_0&=1-\mu/4-g/2,\label{eq:transy}\\
   H&\le H_\tau+\epsilon/2,\quad \tau\ge\kappa,
          &\Xi&=(\Sigma-\theta)\xi/2+\theta/4,\notag\\
   H_\tau&=V_T+y^2+5/2-7\chi+(\tau-4)V_w+8R_j+\Xi .\notag
\end{align}
For clarity on the corrections, the integrated derivative of $u$ gives
\[
 \E u'/M\ge 2-\bar\mu/4-g/2+\Sigma/2-\theta\xi/(d+4-\bar\mu).
\]
This uses the bound on $\E(bu)/M$ in (6.16) there with $b'=\bar a$, $b(0)=0$. The left side equals $1+y$. The bound for $H$ uses $4u'-\bar a$ in (6.23) there in place of $4u'-a$, increasing the bound by $\epsilon\E w/M$. No bound on the sign of the translated $j$ has been assumed.

In particular $\mu<29/40$. Indeed the proof of Proposition~7.2 there applies unchanged by~\eqref{eq:transmeans}--\eqref{eq:transy} up to $\mu=1$. For larger $\mu$ use the unrelaxed denominator $d+4-\bar\mu$ in the preceding display.

If $\mu\ge1$, then $\xi\le1+g\le3/2$ and $y\le1/4$. But completing the square in $\theta$ with $4-\bar\mu\ge3$ gives $y\ge 1-1/4-1/4-\kappa(3/2)^2/18>1/4$. This argument also justifies using a positive denominator in~\eqref{eq:transy}.

\subsection{Paying for the derivative}

In the following two ranges we use the algebraic identities in \citet[Sections~6 and 7]{lopattofield} with the translated variables. The variance tests (6.22) there have the form
\[
          \Var(f)/M^2-2\eta\,\E(f'u)/M^2+\eta^2 H\ge0.
\]
We record the error in their translated versions explicitly.

\lead{Small coefficient.}
Suppose $0<\mu\le 11/20$. Take $L_a,L_T$ as defined by the right sides of (7.1) there, with $H_{11/40}$ in both. Then
\[
                 L_a\ge -13\epsilon/18,\qquad
                 L_T\ge -189\epsilon/200.
\]
Indeed the derivative term for $w-a$ at $\eta=1/3$ is $4R_a+2R_j-\epsilon$. For $T-w$ at $\eta=3/10$ it is at least $4R_a+R_j-3\epsilon/2$ by the bound on $T'$. In both cases add the cost $\eta^2\epsilon/2$ for $H$. These are the only changes. With~\eqref{eq:transmeans} the algebraic identity (7.2) there gives
\[
 O+6\epsilon\ge
 \frac{11}9(y^2+y)-\frac{7087}{4950}-\frac79\Xi+
 \left(6-\frac{601}{100}\frac{13}{18}
        -\frac{11}9\frac{189}{200}-\frac1{25\mu}\right)\epsilon .
\]
In the use of (7.2), $R_j\ge(9/11)R_a-\epsilon/(2\mu)$ suffices.

Put $z_*=k+3/2$. As in the proof of Proposition~7.1 there we obtain
\[
 \Xi\le z_*(y-29/40)+\kappa\left(\frac{20 z_*^2}{69}
                       -\frac{z_*}2+\frac14\right)-\epsilon/4 .
\]
Indeed~\eqref{eq:transy} first gives the bound with $\xi(y-a_0)$ and $\xi$ in place of $z_*(y-29/40)$ and $z_*$. The quadratic expression is positive and increasing for $\xi\ge1$. For the first term the function $(1+g)(y-1+\mu/4+g/2)/\mu$ is convex in $g$. Its larger endpoint on $[0,\mu/2]$ is $\mu/2$, since the difference of endpoint values is $(y-1)/2+1/4+\mu/4>0$ by $y\ge k-1/2$. At that endpoint $a_0=1-\mu/2\ge29/40$.

The resulting bound is increasing in $y\ge k-\epsilon/2$ since $k\ge9/11$. Substitute this lower endpoint. The part independent of $\epsilon$ is exactly the polynomial in (7.4) there, at least $2/25$ at $k=9/11$, with derivative greater than one for $k\ge9/11$. The coefficient of $\epsilon$ is
\[
  6-\frac{601}{100}\frac{13}{18}-\frac{11}9\frac{189}{200}
       -\frac{k+1}{25}+\frac7{36}-\frac12(5k/3+1/18).
\]
It equals $-413/4950$ at $k=9/11$ and has slope greater than $-1$. The coefficient of $\epsilon^2$ is $11/36$. Since $0\le\epsilon\le1$ the minimum is bounded below by $2/25-(413/4950)^2/(4\cdot11/36)>7/100$.

\lead{Intermediate coefficient.}
Suppose $11/20\le\mu\le29/40$. Use the five expressions $R_{\Box},R_C,R_1,R_2,R_{1/3}$ of \citet[(6.27)--(6.29)]{lopattofield}, defined algebraically with the translated variables. Then
\[
 R_\Box,R_C,R_{1/3}\ge0,\qquad
 R_1\ge-\frac{1729}{50}\epsilon,\qquad
 R_2\ge-\frac{889}{8}\epsilon .
\]
Indeed $R_C,R_{1/3}$ follow from~\eqref{eq:transmeans} and a variance. For $7w-6a$ and $10T-9w$ the derivative expectations after division by $M^2$ are respectively $26R_a+14R_j-6\epsilon$ and at least $42R_a+12R_j-15\epsilon$. Take the two variance tests with $\eta=13/5,7/2$, using $H_\kappa+\epsilon/2$.

To justify $R_\Box$, the essential point is that the bound (6.15) there survives even if $K=j-ka=u'-a/\mu$ is negative. Put $e=w-X/\mu$ and $c_*=49/20-2\mu\ge\max(1,3(1-\mu))$. Then
\[
       e'=2u(K+\epsilon M/\mu)\ge0,\qquad
       K'\le u\big(u'+(2/\mu-3)\bar a\big)\le c_* u .
\]
Since $K(0)=e(0)=0$, integration on $K>0$ gives $K_+^2\le c_* e$. On $K<0$,
\[
       -K\le \frac{\epsilon M X}{\mu\bar\mu}\le e,\qquad -K\le1,
\]
using $w\ge X/\bar\mu$. This proves $K^2\le c_*e$ everywhere, as needed. In particular $R_\Box$ is still a sum of nonnegative terms.

In the covariance estimate of Lemma~7.4 there write $\mathcal H=(9+8\mu)/(4\mu^2)$,
$h_0=\mathcal H-1/2$, $B=16/5+(2h_0+2/5)g$ and $q_0=(3+8\mu-8g)/50$.
Its upper bound (7.13) uses $-\E(\bar a w)/M^2$ and hence now gives $H\le h_0+\chi+\epsilon/2$. The derivative test on $a$ then gives
\[
       4(1/2-\chi-\epsilon/2)^2
                           \le 2g\chi(h_0+\chi+\epsilon/2) .
\]
Expanding as in (7.14) gives $B\chi\ge24/25-2\epsilon$, since the residual terms $(4-g)\chi\epsilon+\epsilon^2$ and the original square and $g/50$ are nonnegative. Thus using $\chi\ge0$ when $\epsilon\ge12/25$ and $B q_0<24/25$ gives
\[
                  \chi\ge (1-25\epsilon/12)q_0
                              \ge q_0-(11/30)\epsilon .
\]

Apply the algebraic Lemma~7.5 there with its exact multipliers, writing $\mathcal R$ for the positive coefficient of $\chi$. With no translation cost, the supporting line of slope $10/3$ and strict bound $4ac-b^2>0$ in Lemmas~7.3 and 7.5 give a strictly positive lower bound when $\chi$ is replaced by $q_0$. The additional term $\epsilon/(4\xi)$ in~\eqref{eq:transy} contributes at least $\epsilon/3$ in that supporting line, since $\xi\le51/22$. Thus the net extra contribution to the lower bound for $O+6\epsilon$ is at least
\[
  \epsilon\left(\frac{19}3-\frac{1729}{50}\lambda_1
                 -\frac{889}{8}\lambda_2-\frac{11}{30}\mathcal R\right)>0.
\]
Here the parenthesis is positive throughout the domain with $0\le g\le\mu/2$. To verify, maximize $\mathcal R$ at $g=0$ using (A.4) there. Multiply the parenthesis by $D_0=207-176\mu>0$ and substitute (A.2). Explicitly put
\begin{align*}
 P_3&=218058730848\mu^3-299524062427\mu^2+115931336840\mu-291720000,\\
 P_R&=-218058730848\mu^3+580543404659\mu^2-492344180708\mu+135174628560.
\end{align*}
Then $\mathcal R(\mu,0)=(P_3+P_R)/(73125000 D_0)$,
$\lambda_1=(111576-29909\mu-63240\mu^2)/(4680 D_0)$ and $\lambda_2=(24-31\mu)/2250$. The cubic terms cancel. The product at $g=0$ is
\[
 \frac{-954550244160+3332966576298\mu-2657272439552\mu^2}{2193750000}.
\]
For $\mu=(22+7t)/40$ its coefficients on $(1-t)^2,2t(1-t),t^2$ all exceed $29$ by direct expansion. Thus the gain is larger than $\epsilon/4$ since $D_0\le551/5$. Together with the small range this gives a common lower bound $7\epsilon/100$ in~\eqref{eq:transgain}.

\lead{Zero temperature.}
Use terminal $\beta^{-1}\log\cosh(\beta x)$ and coefficient $\min(\gamma,\beta)$, using the right-continuous representative on $[0,T)$ and setting its terminal value to $\beta$. In the units of \citet{lopattofield}, multiply space and value by $\beta$, time by $\beta^2$ and divide the coefficient by $\beta$. The horizon is $\beta^2 T$, the initial field is $\beta h$, and the coefficient is an admissible distribution function in those time units. The strict tests $\Gamma<t S$ and $S'>0$ persist for large $\beta$ at the corresponding time. Indeed in the original units the values converge uniformly by the control formula. On any compact subinterval of the constant piece the heat recursion gives convergence of spatial derivatives through fourth order and uniform derivative bounds. On earlier compact prefixes spatial gradients converge by convexity and local smoothness of the limit. Coupling the diffusions uses the local Lipschitz bound on the limiting drift, boundedness of both drifts on such prefixes, and localization. Thus $S,S',S''$ converge in original units by the moment formulas.

The positive margin just proved gives $S''-3(S')^2/(2S)\ge c(S')^2/S$ for an absolute $c>0$, since $\epsilon\le1$. This statement has the same form in either time scale. Passing to the limit proves Lemma~\ref{lem:fieldcross}.\fin
\clearpage
\begingroup\small\raggedright

\endgroup
\end{document}